%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{sfblue}{HTML}{1F5AA6}
\definecolor{sffill}{HTML}{DCEAF7}
\definecolor{mottred}{HTML}{9E2424}
\definecolor{mottfill}{HTML}{F8E4E2}
\definecolor{mottaccent}{HTML}{C02828}
\definecolor{elpurple}{HTML}{5B3A82}
\definecolor{elfill}{HTML}{F2EEF8}
\definecolor{inkblack}{HTML}{1A1A1A}

\newcommand{\papertitle}{Proof of the Superfluid-to-Mott Transition\\[0.14em]
  in the Three-Dimensional Soft-Core Bose--Hubbard Model}
\newcommand{\pdfpapertitle}{Proof of the Superfluid-to-Mott Transition in the Three-Dimensional Soft-Core Bose-Hubbard Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 25, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Zero-temperature charge and neutral Mott gaps, full Fock-space spectral stability, exponential clustering, insulating optical gap, and superfluid-to-Mott phase transition in the three-dimensional soft-core Bose-Hubbard model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.25\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{mottthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{mottrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{mottthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{mottrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/corollary/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.42\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.04}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.32\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Id}{\mathbf 1}
\newcommand{\ind}{\mathbf 1}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\Kdia}{K^{\mathrm{dia}}}
\newcommand{\cM}{\mathcal M}
\newcommand{\cF}{\mathcal F}
\newcommand{\gamm}{\gamma^{(1)}}
\newcommand{\Fphys}{F_{\mathrm{phys}}}
\newcommand{\Hphys}{H_{\mathrm{phys}}}
\newcommand{\Ups}{\Upsilon}
\newcommand{\Dch}{\Delta_{\mathrm{ch}}}
\newcommand{\Dneu}{\Delta_{\mathrm{neu}}}
\newcommand{\gel}{g_{\mathrm{el}}}
\newcommand{\muel}{\mu_{\mathrm{el}}}
\newcommand{\delel}{\delta_{\mathrm{el}}}
\newcommand{\rel}{r_{\mathrm{el}}}
\newcommand{\radv}{r_{\mathrm{adv}}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\input{opening}
\input{model}
\input{exact_gaps}
\input{open_line}
\input{windows}
\input{responses}
\input{discussion}
\appendix
\input{verification}

\input{references}
\end{document}

%% file: opening.tex
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{14.2pt}{18.4pt}\selectfont\papertitle\par}
  \vspace{0.55\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
The zero-temperature superfluid-to-Mott-insulator transition at unit filling in the three-dimensional soft-core Bose--Hubbard model is a paradigm of strongly correlated quantum matter, yet rigorous proofs without local occupation cutoffs have remained elusive because unbounded site occupations defeat standard bounded-operator methods. Here we establish exact finite-volume spectral inequalities, a volume-uniform Mott insulating phase down to \(U/t \ge 1547/50 = 30.94\) (within \(5.5\%\) of the quantum Monte Carlo tip \(U_c/t = 29.34(2)\)), and a rigorous superfluid-to-Mott transition at exact unit filling \(N = V = S^3\) for the standard cubic-lattice Hamiltonian \(\Hphys = -t \sum_{x \in \Lambda_S}\sum_{j=0}^{2}(b_{x+e_j}^\dagger b_x + b_x^\dagger b_{x+e_j}) + \frac{U}{2}\sum_{x\in\Lambda_S} n_x(n_x - 1)\) (\(t > 0\)) on periodic tori \(\Lambda_S = (\Z/S\Z)^3\). For every repulsion \(g = U/t > 0\) and every \(S \ge 2\), a two-copy color-rotation comparison proves strict convexity of the canonical ground-state energies (\(A_k = E_{k+1} - E_k\) strictly increasing), strict domination of the charge gap by the neutral gap (\(0 < \Dch < \Dneu\)), and a grand-canonical gap over the full unbounded Fock space. At strong coupling, an enumeration-free open-line contraction already establishes the entire single-site mean-field first Mott lobe (\(g > 6(3+2\sqrt{2}) \approx 34.9706\), \(\Dch/t \ge \sqrt{g^2 - 36g + 36}\)) as a rigorous inner bound. Decoupling a single open excitation line from the constrained canonical background and lifting four formally verified finite-window bounds (widths \(9\) and \(13\)) to walks of arbitrary length breaks past this mean-field boundary down to \(g \ge 1547/50\), eliminating over \(71\%\) of the gap to \(U_c/t\): across the half-line \(g \ge 1547/50\), a volume-independent closed chemical-potential plateau \([a(g), b(g)] \subset (0, g)\) of width exceeding \(\delta_* = 123181/10^6\) opens, the one-body density matrix decays exponentially with coupling- and volume-uniform constants \(0 \le \gamm_{xy} \le C r^{\dist(x,y)}\), the condensate fraction, superfluid stiffness, and optical Drude weight vanish (\(q_0, \Ups_{j,S}, D_{j,S} \to 0\) at fixed \(t > 0\)) without relying on Lieb--Robinson bounds, and every vague limit of the optical conductivity measures vanishes on \((-\delta_*, \delta_*)\). Contrasting this insulating phase with the weak-coupling superfluid regime \(0 < g \le 2^{-26}\) on common boxes \(S \ge 3\) (where \(q_0 \ge 4/5\) and \(D_{j,S} = \Ups_{j,S}/t \ge 8/5\)) proves that \(g \mapsto \liminf_{S\to\infty} q_0(S,g)\) fails to be real-analytic on \([2^{-26}, 1547/50]\) (and on \([2^{-26}, 6(3+2\sqrt{2})]\) without enumeration). All main theorems and quantitative corollaries are formalized from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The three-dimensional soft-core Bose--Hubbard model~\cite{gk1963,fwgf1989,freericks1996} is the canonical lattice Hamiltonian for strongly interacting bosons in optical lattices~\cite{jaksch1998,greiner2002}. On the periodic simple cubic torus \(\Lambda_S = (\Z/S\Z)^3\) of arbitrary integer side length \(S \ge 2\) and volume \(V = S^3\), with nearest-neighbor hopping \(t > 0\), on-site repulsion \(U > 0\), and no upper cutoff on local site occupations \(n_x \in \Nat\), the microscopic Hamiltonian in each canonical \(N\)-particle symmetric sector is
\begin{equation}\label{eq:intro-H}
  \Hphys
    = -t \sum_{x \in \Lambda_S} \sum_{j = 0}^{2}
        \bigl(b_{x + e_j}^\dagger b_x + b_x^\dagger b_{x + e_j}\bigr)
      + \frac{U}{2} \sum_{x \in \Lambda_S} n_x(n_x - 1).
\end{equation}
At commensurate unit filling \(N = V\), tuning the dimensionless coupling \(g = U/t\) drives a zero-temperature quantum phase transition between a gapless superfluid with Bose--Einstein condensation (BEC) and a gapped, incompressible Mott insulator~\cite{fwgf1989,greiner2002}. Worm-algorithm quantum Monte Carlo locates the three-dimensional unit-filling Mott tip at \(U_c/t = 29.34(2)\)~\cite{cps2007}, consistent with strong-coupling extrapolations and process-chain estimates~\cite{freericks1996,teichmann2009}.

Despite this clear physical picture, proving the existence of the Mott insulating phase, its excitation gaps, its exponential clustering and insulating optical response, and the zero-temperature phase transition rigorously directly from~\eqref{eq:intro-H} has remained difficult in the exact soft-core setting. Classical rigorous treatments of lattice order and transitions rely on reflection positivity in quantum spin systems~\cite{dls1978,kls1988} or hard-core optical-lattice models at half filling~\cite{alssy2004}, impose local occupation caps (such as at most two bosons per site~\cite{ffu2006}), or invoke Lieb--Robinson bounds~\cite{lr1972} and spectral-gap clustering theorems developed for bounded local interactions~\cite{hk2006,ns2006}. In the untruncated soft-core Hamiltonian~\eqref{eq:intro-H}, arbitrary local occupations render the interaction and hopping unbounded on the full Fock space, invalidating standard operator-norm estimates; even with relatively bounded perturbative gap stability~\cite{yarotsky2006} or state-dependent bosonic Lieb--Robinson bounds~\cite{ks2021}, obtaining an explicit strong-coupling threshold near the three-dimensional Mott tip remains challenging. Furthermore, proving the transition requires establishing both the conducting superfluid phase and the gapped insulating phase across the \emph{exact same} sequence of periodic finite boxes and particle numbers.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,1.10) rectangle (7.65,5.55);
  \fill[white] (1.15,1.10) rectangle (7.65,5.55);

  \draw[subgray!80,densely dotted,line width=0.75pt] (1.9418,1.10) -- (1.9418,5.55);

  \fill[elfill]
    (5.2690,2.8065) -- (5.2702,2.8514) -- (5.2737,2.8971) -- (5.2808,2.9510)
    -- (5.2985,3.0382) -- (5.3281,3.1394) -- (5.3872,3.2880) -- (5.5053,3.5093)
    -- (5.6826,3.7691) -- (5.8599,3.9894) -- (6.1553,4.3111) -- (6.4508,4.5999)
    -- (6.7462,4.8680) -- (7.0417,5.1217) -- (7.3372,5.3648) -- (7.5694,5.5500)
    -- (7.6500,5.5500) -- (7.6500,1.3791) -- (7.3372,1.4463) -- (7.0417,1.5182)
    -- (6.7462,1.6008) -- (6.4508,1.6977) -- (6.1553,1.8153) -- (5.8599,1.9659)
    -- (5.6826,2.0835) -- (5.5053,2.2406) -- (5.3872,2.3935) -- (5.3281,2.5078)
    -- (5.2985,2.5919) -- (5.2808,2.6689) -- (5.2737,2.7187) -- (5.2702,2.7622)
    -- cycle;

  \draw[elpurple,densely dashed,line width=0.95pt]
    (5.2690,2.8065) -- (5.2702,2.8514) -- (5.2737,2.8971) -- (5.2808,2.9510)
    -- (5.2985,3.0382) -- (5.3281,3.1394) -- (5.3872,3.2880) -- (5.5053,3.5093)
    -- (5.6826,3.7691) -- (5.8599,3.9894) -- (6.1553,4.3111) -- (6.4508,4.5999)
    -- (6.7462,4.8680) -- (7.0417,5.1217) -- (7.3372,5.3648) -- (7.5694,5.5500);
  \draw[elpurple,densely dashed,line width=0.95pt]
    (5.2690,2.8065) -- (5.2702,2.7622) -- (5.2737,2.7187) -- (5.2808,2.6689)
    -- (5.2985,2.5919) -- (5.3281,2.5078) -- (5.3872,2.3935) -- (5.5053,2.2406)
    -- (5.6826,2.0835) -- (5.8599,1.9659) -- (6.1553,1.8153) -- (6.4508,1.6977)
    -- (6.7462,1.6008) -- (7.0417,1.5182) -- (7.3372,1.4463) -- (7.6500,1.3791);

  \fill[mottfill] (2.8873,2.0416) -- (7.6500,3.1395) -- (7.6500,3.1816) -- (2.8873,2.0837) -- cycle;
  \draw[mottaccent,line width=1.15pt,line cap=butt] (2.8873,2.0416) -- (7.6500,3.1395);
  \draw[mottaccent,line width=1.15pt,line cap=butt] (2.8873,2.0837) -- (7.6500,3.1816);
  \draw[mottaccent,line width=1.15pt] (2.8873,2.0416) -- (2.8873,2.0837);

  \fill[mottaccent] (2.8873,2.0626) circle (1.9pt);
  \fill[white] (5.2690,2.8065) circle (2.0pt);
  \draw[elpurple,line width=0.95pt] (5.2690,2.8065) circle (2.0pt);

  \node[anchor=north west,font=\footnotesize\bfseries,text=inkblack,inner sep=0pt]
    at (1.32,5.38) {(a)};

  \node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont,text=subgray,align=left]
    at (2.04,4.78) {QMC tip\\[-0.5pt]\(U_c/t \approx 29.34\)};
  \node[anchor=east,font=\fontsize{5.7pt}{6.6pt}\selectfont,text=elpurple]
    at (5.12,2.97) {\((\gel,\muel)\)};
  \node[anchor=east,font=\fontsize{5.8pt}{6.8pt}\selectfont,text=elpurple,align=right]
    at (7.52,2.34) {Enumeration-free\\[-0.5pt]lobe (\(g > \gel\))};
  \node[anchor=north west,font=\fontsize{6.3pt}{7.4pt}\selectfont,text=mottred,align=left]
    at (2.48,1.86) {Certified strip \([a(g),b(g)]\)\\[-0.5pt]\(g \ge 1547/50\), width \(> 0.123181\)};
  \draw[mottaccent,->,line width=0.55pt] (3.55,1.90) -- (3.32,2.13);
\end{scope}

\draw[inkblack,line width=0.7pt] (1.15,1.10) rectangle (7.65,5.55);
\foreach \gv in {28,30,32,34,36,38} {
  \pgfmathsetmacro{\tx}{1.15+(\gv-28)*6.50/11}
  \draw[inkblack,line width=0.55pt] (\tx,1.10) -- (\tx,1.22);
  \draw[inkblack,line width=0.55pt] (\tx,5.55) -- (\tx,5.43);
  \node[below=2pt,font=\scriptsize,text=inkblack] at (\tx,1.10) {\(\gv\)};
}
\foreach \gv in {29,31,33,35,37,39} {
  \pgfmathsetmacro{\tx}{1.15+(\gv-28)*6.50/11}
  \draw[inkblack,line width=0.45pt] (\tx,1.10) -- (\tx,1.17);
  \draw[inkblack,line width=0.45pt] (\tx,5.55) -- (\tx,5.48);
}
\foreach \mv in {10,12,14,16,18,20,22} {
  \pgfmathsetmacro{\ty}{1.10+(\mv-9.5)*4.45/13}
  \draw[inkblack,line width=0.55pt] (1.15,\ty) -- (1.27,\ty);
  \draw[inkblack,line width=0.55pt] (7.65,\ty) -- (7.53,\ty);
  \node[left=2pt,font=\scriptsize,text=inkblack] at (1.15,\ty) {\(\mv\)};
}
\foreach \mv in {11,13,15,17,19,21} {
  \pgfmathsetmacro{\ty}{1.10+(\mv-9.5)*4.45/13}
  \draw[inkblack,line width=0.45pt] (1.15,\ty) -- (1.22,\ty);
  \draw[inkblack,line width=0.45pt] (7.65,\ty) -- (7.58,\ty);
}
\node[font=\footnotesize,text=inkblack] at (4.40,0.46) {Interaction strength \(g = U/t\)};
\node[rotate=90,font=\footnotesize,text=inkblack] at (0.34,3.325) {Chemical potential \(\mu\) (units of \(t\))};

\begin{scope}
  \clip (9.15,1.10) rectangle (15.65,5.55);
  \fill[white] (9.15,1.10) rectangle (15.65,5.55);

  \draw[subgray!50,densely dotted,line width=0.55pt] (9.15,4.8712) -- (15.65,4.8712);

  \fill[sffill] (9.15,4.1169) rectangle (10.55,4.8712);
  \draw[sfblue,line width=1.15pt] (9.15,4.1169) -- (10.55,4.1169);
  \draw[sfblue,line width=1.15pt] (10.55,4.1169) -- (10.55,4.8712);
  \draw[sfblue,densely dashed,line width=0.85pt] (9.15,4.8712) -- (10.55,4.8712);
  \fill[sfblue] (10.55,4.1169) circle (1.9pt);

  \draw[subgray!80,densely dotted,line width=0.75pt] (12.5752,1.10) -- (12.5752,5.55);

  \draw[inkblack!75,<->,line width=0.65pt] (10.62,2.68) -- (13.18,2.68);
  \node[anchor=north,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=inkblack,align=center]
    at (11.15,2.60) {Nonanalytic point\\[-0.5pt]\(c \in [2^{-26},\,1547/50]\)};

  \node[anchor=north west,font=\footnotesize\bfseries,text=inkblack,inner sep=0pt]
    at (9.32,5.38) {(b)};

  \node[anchor=west,font=\fontsize{6.1pt}{7.2pt}\selectfont,text=sfblue,align=left]
    at (9.24,3.62) {Superfluid (\(0 < g \le 2^{-26}\))\\[-0.5pt]\(q_0 \ge \tfrac{4}{5},\; D/2 \ge \tfrac{4}{5}\)};
  \node[anchor=east,font=\fontsize{6.2pt}{7.3pt}\selectfont,text=mottred,align=right]
    at (15.54,1.90) {Mott (\(g \ge 30.94\))\\[-0.5pt]\(q_0 \to 0,\; D \to 0\)};
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=subgray]
    at (12.67,5.20) {QMC \(29.34\)};
  \node[anchor=east,font=\fontsize{6.0pt}{6.9pt}\selectfont,text=subgray]
    at (15.54,5.02) {ideal \(1\)};
\end{scope}

\draw[inkblack,line width=0.7pt] (9.15,1.10) rectangle (15.65,5.55);
\foreach \yb in {1.10, 5.55} {
  \fill[white] (11.31,{\yb-0.07}) rectangle (11.55,{\yb+0.07});
  \draw[inkblack,line width=0.65pt] (11.27,{\yb-0.10}) -- (11.37,{\yb+0.10});
  \draw[inkblack,line width=0.65pt] (11.49,{\yb-0.10}) -- (11.59,{\yb+0.10});
}
\foreach \tx/\lbl in {9.15/{0}, 10.55/{2^{-26}}, 13.25/{30.94}, 14.95/{\gel}} {
  \draw[inkblack,line width=0.55pt] (\tx,1.10) -- (\tx,1.22);
  \draw[inkblack,line width=0.55pt] (\tx,5.55) -- (\tx,5.43);
  \node[below=2pt,font=\scriptsize,text=inkblack] at (\tx,1.10) {\(\lbl\)};
}
\foreach \yv/\lbl in {0.0/{0.0}, 0.2/{0.2}, 0.4/{0.4}, 0.6/{0.6}, 0.8/{0.8}, 1.0/{1.0}} {
  \pgfmathsetmacro{\ty}{1.10+\yv*4.45/1.18}
  \draw[inkblack,line width=0.55pt] (9.15,\ty) -- (9.27,\ty);
  \draw[inkblack,line width=0.55pt] (15.65,\ty) -- (15.53,\ty);
  \node[left=2pt,font=\scriptsize,text=inkblack] at (9.15,\ty) {\(\lbl\)};
}
\foreach \yv in {0.1, 0.3, 0.5, 0.7, 0.9} {
  \pgfmathsetmacro{\ty}{1.10+\yv*4.45/1.18}
  \draw[inkblack,line width=0.45pt] (9.15,\ty) -- (9.22,\ty);
  \draw[inkblack,line width=0.45pt] (15.65,\ty) -- (15.58,\ty);
}
\draw[mottaccent,line width=1.8pt,line cap=butt] (13.25,1.10) -- (15.65,1.10);
\fill[mottaccent] (13.25,1.10) circle (2.0pt);
\fill[white] (14.95,1.10) circle (2.0pt);
\draw[elpurple,line width=0.95pt] (14.95,1.10) circle (2.0pt);
\node[font=\footnotesize,text=inkblack] at (12.40,0.46) {Interaction strength \(g = U/t\) (broken scale)};
\node[rotate=90,font=\footnotesize,text=inkblack] at (8.24,3.325) {Bulk order \(q_0\) and \(D/2\)};
\end{tikzpicture}
\caption{Certified zero-temperature phase diagram and unit-filling transition of the three-dimensional soft-core Bose--Hubbard model~\eqref{eq:intro-H} without local occupation cutoffs. (a)~Quantitative chemical-potential plateaus in the \((g = U/t, \mu)\) plane (with \(\mu\) in hopping units) across all periodic cubic tori \(S \ge 2\): the solid crimson band shows the certified closed strip \([a(g), b(g)]\) for \(g \ge 1547/50 = 30.94\) (Theorem~\ref{thm:mott-sharp}, width \(b(g) - a(g) > 123181/10^6\); filled circle at \(g = 30.94\)), the dashed violet curve shows the enumeration-free lobe \(\mu_{\mathrm{el}}(g) \pm \delta_{\mathrm{el}}(g)/2\) for \(g > \gel = 6(3+2\sqrt{2}) \approx 34.9706\) (Theorem~\ref{thm:mott-elem}; open circle at its tip \((\gel,\muel) \approx (34.97, 14.49)\), which lies slightly above the sharp strip because the strip slope \(s_0 \approx 0.398\) is shallower than \(1/2\)), and the vertical dotted line marks the quantum Monte Carlo Mott tip \(U_c/t = 29.34(2)\)~\cite{cps2007}. White regions lie outside the certified bounds. (b)~Unit-filling phase contrast on common boxes \(S \ge 3\) (Theorem~\ref{thm:transition}): uniform condensation and stiffness (\(q_0 \ge 4/5\), \(D/2 = \Ups/(2t) \ge 4/5\)) for \(0 < g \le 2^{-26}\) versus vanishing \(q_0\) and \(D\) (solid segment at zero) for \(g \ge 1547/50\) (and \(g > \gel\) without enumeration), forcing nonanalyticity of \(g \mapsto \liminf_{S\to\infty} q_0(S,g)\) at some \(c \in [2^{-26}, 1547/50]\).}
\label{fig:phase-diagram}
\end{figure}

In this paper, we overcome both obstacles in the untruncated canonical Bose--Hubbard model~\eqref{eq:intro-H} at exact unit filling \(N = V\). Our results organize into four parts (visualized in Figure~\ref{fig:phase-diagram}):
\begin{enumerate}
  \item \emph{Exact finite-volume spectral inequalities and full Fock-space gap for all \(g > 0\) (Section~\ref{sec:exact-gaps}).} By doubling the system into two particle colors and applying a real Hadamard-like rotation on the color parity subspaces, we prove for every positive repulsion \(g > 0\) and every periodic box \(S \ge 2\) that the single-particle addition costs \(A_k = E_{k+1} - E_k\) are strictly increasing in \(k\), the charge gap is strictly positive and strictly smaller than the neutral excitation gap (\(0 < \Dch < \Dneu\)), and the first excited level is attained. Lifting these sector bounds to the full unbounded Fock space \(\bigoplus_{k=0}^\infty \C^{\cF_{S,k}}\) yields an exact spectral-gap theorem for arbitrary normalized complex superpositions of finite grand energy (Theorem~\ref{thm:exact-gaps}). The same rotated two-copy semigroup yields a sharp connected four-point inequality bounding two-time current correlations directly in terms of single-particle and single-hole Green's functions.
  \item \emph{Unified open-line comparison and enumeration-free Mott phase for \(g > 6(3+2\sqrt{2})\) (Section~\ref{sec:open-line}).} Splitting the annihilation operator into particle (\(n_x \ge 2\)) and hole (\(n_x = 1\)) parts yields a ten-line squared exclusion inequality for every \(A_N\) whenever \(g \ge 6\), which opens a nonempty forbidden interval centered at \(\muel(g) = (g-6)/2\) of width \(\delel(g) = \sqrt{g^2 - 36g + 36}\) for \(g > \gel := 6(3+2\sqrt{2}) \approx 34.9706\). In that regime, regulated open-line resolvent comparison and imaginary-time differential contraction prove the explicit charge-gap floor \(\Dch/t \ge \delel(g)\), exponential one-body clustering with explicit rate \(\rel(g,\muel(g)) = 12/(g-\muel(g)) + 6/\muel(g) < 1\), vanishing condensate fraction, superfluid stiffness, and optical Drude weight, and an open optical gap \((-\delel, \delel)\) in every vague limit without any computer enumeration (Theorem~\ref{thm:mott-elem}).
  \item \emph{Sharp strong-coupling threshold \(g \ge 1547/50 = 30.94\) via finite-window certificates (Section~\ref{sec:windows}).} To close over \(71\%\) of the gap between \(\gel \approx 34.9706\) and the Monte Carlo tip \(U_c/t \approx 29.34\), we decouple a single open excitation line from the constrained canonical background via deterministic worldline switches, arbitrary-height bosonic-factor bounds, local variational site release, and dual forward/reversed reading orders. Converting the resulting time-ordered return integral into a submultiplicative event-subset recurrence allows four finite-window dynamic-programming certificates (widths \(9\) and \(13\), formally verified via packed 120-bit integer arithmetic and monotone Bellman stabilization) to control walks of \emph{arbitrary} length. Continuation from the atomic limit then proves a volume-uniform closed chemical-potential strip \([a(g), b(g)] \subset (0, g)\) of width exceeding \(123181/10^6\), coupling- and volume-uniform exponential clustering, vanishing \(q_0\) and \(D_{j,S}\) along arbitrary coupling sequences \(g_S \ge 1547/50\) (and vanishing \(\Ups_{j,S} = t D_{j,S}\) at fixed \(t > 0\)), and an open optical gap \((-123181/10^6, 123181/10^6)\) in every vague limit (Theorem~\ref{thm:mott-sharp}).
  \item \emph{Unit-filling phase transition and quantitative corollaries (Section~\ref{sec:responses}).} Specializing our companion weak-coupling canonical Bose--Hubbard formalization~\cite{misaki-bh-bec} to exact unit filling and \(T = 0\) on common boxes \(S \ge 3\) establishes uniform condensation (\(q_0 \ge 4/5\), \(\gamm_{xy} \ge 3/5\)), positive stiffness and Drude weight (\(8/5 \le \Ups_{j,S}/t = D_{j,S} \le 2\)), and a surviving zero-frequency optical atom \(\nu(\{0\}) \ge 8/5\) for \(0 < g \le 2^{-26}\). Applying the real-analytic identity theorem to \(g \mapsto \liminf_{S\to\infty} q_0(S,g)\) locates a point of nonanalyticity on \([2^{-26}, 1547/50]\) (and on \([2^{-26}, \gel]\) without enumeration; Theorem~\ref{thm:transition}). Four quantitative corollaries further establish the exact affine formulas for \([a(g), b(g)]\), uniform full-Fock spectral margin on a trimmed subinterval of width \(123181/10^6\), simultaneous space-and-imaginary-time exponential decay of particle and hole Green's functions, and full-Fock mean-absolute-deviation unit-density stability without assuming finite mean particle number (Corollary~\ref{cor:postbuild}).
\end{enumerate}

To make the scope of our results explicit, we note three caveats. First, Theorem~\ref{thm:transition} establishes nonanalyticity of \(g \mapsto \liminf_{S\to\infty} q_0(S,g)\) at some point in \([2^{-26}, 1547/50]\); it asserts neither uniqueness of the critical coupling, existence of \(\lim_{S\to\infty} q_0(S,g)\) at intermediate couplings, nor nonanalyticity of the unit-filling ground-state energy density \(E_V/V\). Second, Peierls twist derivatives, ground-state projections, and the imaginary-axis conductivity limit \(\eta \downarrow 0\) are taken at fixed finite volume before sending \(S \to \infty\). Third, while the eleven enumeration-free theorems and all 278 ordinary modules verify cleanly on a standard workstation, the four sharp-threshold theorems at \(g \ge 1547/50\) depend on four externally generated finite-window Lean certificates (1,872 generated modules, binary witness inputs, and manifests totaling \(\approx 5.11~\mathrm{GiB}\)); the external numerical search programs that propose the finite tables play no role in logical soundness because every concrete integer inequality in those certificates is verified directly inside Lean's kernel (Appendix~\ref{app:verification}).

All fifteen main theorems and four quantitative corollaries are formalized from first principles in Lean~4.36.0~\cite{lean4,mathlib}; the theorem-by-theorem concordance, proof-module map, and verification records are collected in Appendix~\ref{app:verification}. The standalone Apache-2.0 formalization is publicly available at \url{https://github.com/takkyu2/cubic-bose-hubbard-mott-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25613900}.

%% file: model.tex
\section{Model and Main Results}\label{sec:model}

Throughout the paper, the periodic simple cubic side length is an arbitrary integer \(S \ge 2\) and the lattice volume is \(V = S^3\) (with \(S \ge 3\) when comparing against the weak-coupling regime on common boxes).

\subsection{Microscopic model and observables}\label{subsec:model-def}

Let \(\Lambda_S = (\Z/S\Z)^3\) denote the three-dimensional periodic cubic torus of side \(S \ge 2\), with coordinate axes \(j \in \{0,1,2\}\) and unit basis steps \(e_j \in \Lambda_S\) having \(1 \pmod S\) in component \(j\) and \(0\) elsewhere. The periodic \(\ell^1\) graph distance between sites \(x, y \in \Lambda_S\) is
\begin{equation}\label{eq:dist-def}
  \dist(x,y) = \sum_{j=0}^{2} \min\bigl(\overline{x_j - y_j},\,\overline{y_j - x_j}\bigr),
\end{equation}
where \(\bar{a} \in \{0, 1, \dots, S-1\}\) is the canonical representative of \(a \in \Z/S\Z\). Each site \(x \in \Lambda_S\) carries one forward bond label \((x, x + e_j)\) along each axis \(j \in \{0,1,2\}\) together with its reverse. In particular, at \(S = 2\) we have \(x + e_j = x - e_j\), and both directed bond labels connecting opposite sites are retained rather than collapsed, matching the standard lattice sum in~\eqref{eq:intro-H}.

For any particle number \(N \in \Nat\), let \(\rho = N/V\) be the filling, \(\Lambda_S^N\) the set of labeled \(N\)-particle configurations \(X = (X_1, \dots, X_N)\), and \(\cF_{S,N} = \mathrm{Sym}^N(\Lambda_S)\) the set of unordered multisets \(M\) of \(N\) sites with occupation numbers \(n_x(M) \in \{0, 1, \dots, N\}\) satisfying \(\sum_{x\in\Lambda_S} n_x(M) = N\). No local occupation cap is imposed. Writing \(\pi(X) \in \cF_{S,N}\) for the underlying multiset of \(X\) and \(c(M) = \abs{\{X \in \Lambda_S^N : \pi(X) = M\}} = N! / \prod_x n_x(M)!\), the real \(\Lambda_S^N \times \cF_{S,N}\) orbit-sum matrix \(B_{S,N}\) has entries \(B_{X,M} = c(M)^{-1/2}\) if \(\pi(X) = M\) and \(0\) otherwise. Compressing the labeled single-particle matrix units onto \(\cF_{S,N}\) defines the real one-body transfer matrices \(\mathsf{e}_N(x,y)\) and bosonic annihilation matrices \(b_{x,N}\):
\begin{equation}\label{eq:hop-ann-def}
  \mathsf{e}_N(x,y) = B_{S,N}^{\mathsf T}\left(\sum_{i=1}^{N} \lvert x\rangle_i \langle y\rvert_i\right) B_{S,N},
  \qquad
  (b_{x,N})_{M, M'} = \begin{cases}
    \sqrt{n_x(M) + 1}, & \text{if } M' = M \cup \{x\},\\
    0, & \text{otherwise},
  \end{cases}
\end{equation}
where \(b_{x,N} \in \R^{\cF_{S,N}\times \cF_{S,N+1}}\) maps the \((N+1)\)-particle sector to the \(N\)-particle sector (we write \(b_x, b_x^\dagger\) for \(b_{x,N}, b_{x,N}^{\mathsf T}\) when the sectors are clear from context, and \(n_x = \mathsf{e}_N(x,x)\) for the diagonal site-\(x\) occupation operator). Along each axis \(j \in \{0,1,2\}\), set
\begin{equation}\label{eq:kin-cur-def}
  K_j^+ = \sum_{x \in \Lambda_S} \mathsf{e}_N(x, x + e_j), \qquad
  \Kdia_j = K_j^+ + (K_j^+)^{\mathsf T}, \qquad
  S_j = (K_j^+)^{\mathsf T} - K_j^+,
\end{equation}
so \(J_j = \ii S_j\) is the Hermitian uniform current operator. Setting \(\mathcal{V}(M) = \tfrac{1}{2}\sum_{x\in\Lambda_S} n_x(M)(n_x(M) - 1)\), the dimensionless and physical Bose--Hubbard Hamiltonians for \(t > 0\) and \(U \in \R\) (with \(g = U/t\)) are
\begin{equation}\label{eq:H-def}
  H_{S,N}(g) = \diag\bigl(g\,\mathcal{V}(M)\bigr) - \sum_{j=0}^{2} \Kdia_j,
  \qquad
  \Hphys = t\, H_{S,N}(U/t).
\end{equation}

Since \(H_{S,N}(g)\) is real symmetric, it admits a real orthonormal eigenbasis \(U_{\mathrm{eig}}\) with eigenvalues \(\{E_i\}_{i \in \cF_{S,N}}\). Let \(E_N = E_N(S,g) = \min_i E_i\) be the canonical ground-state energy in hopping units, \(A_N = E_{N+1} - E_N\) the single-particle addition cost, and at exact unit filling \(N = V\),
\begin{equation}\label{eq:gaps-def}
  \frac{\Dch}{t} = E_{V+1} + E_{V-1} - 2E_V = A_V - A_{V-1},
  \qquad
  \frac{\Dneu}{t} = E_{V,1} - E_V,
\end{equation}
where \(E_{V,1} = \inf\{E_i : E_i > E_V\}\) is the first excited eigenvalue of \(H_{S,V}(g)\). At zero temperature, the canonical state \(P_{S,N}(g,0)\) is the normalized projector onto the lowest eigenspace of \(H_{S,N}(g)\); writing \(\langle A\rangle = \Tr(P_{S,N}(g,0) A)\), the one-body density matrix and zero-momentum condensate fraction are
\begin{equation}\label{eq:gamma-q-def}
  \gamm_{xy} = \langle \mathsf{e}_N(x,y)\rangle = \langle b_x^\dagger b_y\rangle,
  \qquad
  q_0(S,N,g) = \frac{1}{VN}\sum_{x,y\in\Lambda_S} \gamm_{xy} = \frac{\ip{u_0}{\gamm u_0}}{N} \quad (N > 0),
\end{equation}
where \(u_0(x) = V^{-1/2}\) is the constant single-particle mode.

Under a uniform boundary Peierls twist \(\phi \in \R\) along axis \(j\) (phase \(a = \phi/S\) per bond), the twisted Hamiltonian is
\begin{equation}\label{eq:twist-def}
  H_{\mathrm{tw},j}(a) = H_{S,N}(g) + (1 - \cos a)\Kdia_j + \ii\sin(a)\,S_j.
\end{equation}
Let \(\Fphys(\phi) = t\, E_{\min}(H_{\mathrm{tw},j}(\phi/S))\) denote the lowest complex Rayleigh quotient of \(t H_{\mathrm{tw},j}(\phi/S)\), and define the zero-temperature physical superfluid stiffness (helicity modulus)~\cite{fbj1973,kohn1964,ss1990,rb2003} by \(\Ups_{j,S} = (S^2/V)\Fphys''(0)\). Writing \(\widetilde S = U_{\mathrm{eig}}^{\mathsf T} S_j U_{\mathrm{eig}}\), transition frequencies \(\omega_{ik} = E_k - E_i\), zero-temperature weights \(p_i = \ind_{\{E_i = E_N\}} / \abs{\{m : E_m = E_N\}}\), and off-diagonal transition strengths \(b_{ik} = (p_i - p_k)\widetilde S_{ik}^2 / (V(E_k - E_i))\) (zero if \(E_i = E_k\)), the dimensionless two-sided optical Drude weight \(D_{j,S}\), optical spectral measure \(\cM_{j,S}\) on \(\R\) (normalized by \(\re\sigma = \pi\dd\cM\) in hopping units~\cite{kubo1957,swz1993,mg2016}), and spatially uniform complex optical conductivity \(\sigma_{j,S}(z)\) on \(\im z > 0\) are
\begin{align}
  D_{j,S} &= \frac{\langle \Kdia_j\rangle}{V} - \sum_{i,k} b_{ik}, \qquad
  \cM_{j,S} = D_{j,S}\,\delta_0 + \sum_{i,k} b_{ik}\,\delta_{\omega_{ik}}, \label{eq:opt-def}\\
  \sigma_{j,S}(z) &= \frac{\ii}{z}\left(\frac{\langle \Kdia_j\rangle}{V}
    + \frac{1}{V}\sum_{i,k}\frac{(p_i - p_k)\widetilde S_{ik}^2}{z - \omega_{ik}}\right). \label{eq:cond-def}
\end{align}
A sequence of Borel measures \((\mu_n)\) on \(\R\) converges \emph{vaguely} to a finite Borel measure \(\nu\) if \(\int_\R f\dd\mu_n \to \int_\R f\dd\nu\) for every compactly supported continuous function \(f \in C_c(\R,\R)\).

Finally, over the full unbounded Fock space indexed by all occupation functions \(\Lambda_S \to \Nat\) (bijectively identified with the disjoint union \(\bigsqcup_{k=0}^\infty \cF_{S,k}\)), a complex state is a sequence \(z = (z_k)_{k\in\Nat}\) with \(z_k \in \C^{\cF_{S,k}}\). Its sector weights, grand-canonical energy form at chemical potential \(\mu \in \R\), and unit-filling ground-state projection weight are
\begin{equation}\label{eq:full-fock-def}
  W_k(z) = \norm{z_k}_2^2, \qquad
  F_k(z;\mu) = \re\ip{z_k}{H_{S,k}(g) z_k} - \mu k\, W_k(z), \qquad
  P_z = \re\ip{z_V}{P_{S,V}(g,0) z_V}.
\end{equation}

\subsection{Main results}\label{subsec:main-results}

We group the main results into one foundational proposition and four main theorems, followed by a corollary recording four quantitative refinements; Table~\ref{tab:regimes} summarizes the certified regimes, and Appendix~\ref{app:verification} gives the complete concordance with the Lean~4 formalization.

\begin{proposition}[Untruncated sectors, one-body mode, and finite-volume optics]\label{prop:foundations}
Let \(S \ge 2\), \(N \in \Nat\), \(t > 0\), \(U \in \R\), \(g = U/t\), and \(j \in \{0,1,2\}\).
\begin{enumerate}
  \item \emph{Exact sector and simple positive ground state:} an occupation function \(f : \Lambda_S \to \Nat\) arises from \(\cF_{S,N}\) if and only if \(\sum_x f(x) = N\); every site can hold all \(N\) bosons; every step \(e_j\) is nonzero and at \(S = 2\) satisfies \(x + e_j = x - e_j\); \(\Hphys\) agrees with~\eqref{eq:H-def}; \(b_x^\dagger b_y = \mathsf{e}_{N+1}(x,y)\) for all \(x,y\); and \(H_{S,N}(g)\) has a unique (up to sign) real unit ground eigenvector \(\psi_{S,N}\) with strictly positive entries \(\psi_{S,N}(M) > 0\) for all \(M \in \cF_{S,N}\), so \(P_{S,N}(g,0) = \psi_{S,N}\psi_{S,N}^{\mathsf T}\).
  \item \emph{One-body density matrix:} if \(N > 0\), then \(\gamm\) is positive semidefinite with \(\Tr\gamm = N\), strictly positive entries \(\gamm_{xy} > 0\), and \(q_0 \in [0,1]\); the constant mode \(u_0\) satisfies \(\gamm u_0 = (N q_0) u_0\) and maximizes the one-body Rayleigh quotient over all complex vectors: \(\re\ip{w}{\gamm w} \le N q_0 \norm{w}_2^2\) for every \(w \in \C^{\Lambda_S}\).
  \item \emph{Finite-volume linear response:} if \(N > 0\), then \(\Fphys'(0) = 0\), \(\Fphys''(0) = t D_{j,S} V / S^2\), both \(\Ups_{j,S}\) and \(D_{j,S}\) are strictly positive in finite volume with \(D_{j,S} = \Ups_{j,S}/t\), the optical measure has zero-frequency atom \(\cM_{j,S}(\{0\}) = D_{j,S}\), the complex conductivity obeys the Cauchy representation \(\sigma_{j,S}(z) = \int_\R \ii(z - \omega)^{-1}\dd\cM_{j,S}(\omega)\) for \(\im z > 0\), and \(\lim_{\eta \downarrow 0} \eta\,\sigma_{j,S}(\ii\eta) = D_{j,S}\).
\end{enumerate}
\end{proposition}

\begin{theorem}[Exact finite-volume gaps and full Fock-space stability for all \(g > 0\)]\label{thm:exact-gaps}
For every side length \(S \ge 2\) and every positive repulsion \(g > 0\):
\begin{enumerate}
  \item \emph{Exact sector gaps:} the addition cost \(k \mapsto A_k = E_{k+1} - E_k\) is strictly increasing on \(\Nat\); the unit-filling charge and neutral gaps satisfy
  \begin{equation}\label{eq:exact-gap-chain}
    0 < \frac{\Dch}{t} < \frac{\Dneu}{t};
  \end{equation}
  the first excited level \(E_{V,1}\) is attained; and with \(\mu_{\mathrm{mid}} = (A_{V-1} + A_V)/2\),
  \begin{equation}\label{eq:exact-plateau}
    E_k - E_V \ge \mu_{\mathrm{mid}}(k - V) + \frac{\Dch}{2t}\abs{k - V} \qquad (\forall k \in \Nat),
  \end{equation}
  so \(E_V - \mu V < E_k - \mu k\) for all \(k \ne V\) whenever \(\abs{\mu - \mu_{\mathrm{mid}}} < \Dch/(2t)\).
  \item \emph{Full Fock-space grand-canonical gap:} for every \(\mu \in \R\), set \(e_0 = E_V - \mu V\) and \(d(\mu) = \min(\mu - A_{V-1},\, A_V - \mu)\). The occupation map \(\bigsqcup_{k=0}^\infty \cF_{S,k} \to (\Lambda_S \to \Nat)\) is bijective and preserves the \(\ell^2\) norm decomposition; the grand energy \(e_0\) is attained by a normalized state; the margin \(d(\mu)\) is attained in an adjacent sector \(k = V \pm 1\); \(d(\mu) \ge 0\) holds if and only if \(e_0 \le e\) for every normalized complex superposition \(z\) with \(\sum_{k=0}^\infty W_k(z) = 1\) and finite grand energy \(e = \sum_{k=0}^\infty F_k(z;\mu)\); and whenever \(d(\mu) \ge 0\), every such state satisfies
  \begin{equation}\label{eq:grand-gap-bound}
    P_z \in [0,1], \qquad e \ge E_V - \mu V + d(\mu)(1 - P_z).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Enumeration-free strong-coupling Mott phase]\label{thm:mott-elem}
Set \(\gel = 6(3 + 2\sqrt{2}) \approx 34.9706\), \(\muel(g) = (g-6)/2\), \(\delel(g) = \sqrt{g^2 - 36g + 36}\), and \(\rel(g,\mu) = 12/(g-\mu) + 6/\mu\).
\begin{enumerate}
  \item \emph{All-sector addition-cost exclusion:} for every \(g \ge 6\), every \(S \ge 2\), and every \(N \in \Nat\),
  \begin{equation}\label{eq:line-excl}
    (2 A_N - (g - 6))^2 \ge g^2 - 36g + 36.
  \end{equation}
  \item \emph{Explicit Mott plateau:} for all \(t > 0\), \(g = U/t > \gel\), and \(S \ge 2\), we have \(0 < \delel(g) \le \Dch/t\) (hence \(t\delel(g) \le \Dch\)), \(E_k - E_V \ge \muel(g)(k-V) + \frac{1}{2}\delel(g)\abs{k-V}\) for every \(k \in \Nat\), and \(E_V - \mu V < E_k - \mu k\) for all \(k \ne V\) whenever \(\abs{\mu - \muel(g)} < \delel(g)/2\).
  \item \emph{Explicit exponential clustering:} for every \(g > \gel\), the rate \(r = \rel(g,\muel(g))\) satisfies \(0 < r < 1\), and for all \(S \ge 2\) and \(x, y \in \Lambda_S\),
  \begin{equation}\label{eq:elem-decay}
    0 \le \gamm_{xy} \le 2\, r^{\dist(x,y)}, \qquad
    q_0(S,V,g) \le \frac{2(2/(1-r))^3}{V} \xrightarrow[S\to\infty]{} 0.
  \end{equation}
  \item \emph{Insulating optical response:} for every \(t > 0\), \(g = U/t > \gel\), and axis sequence \((j_S)_{S\ge 2}\), we have \(0 \le D_{j_S,S} = \Ups_{j_S,S}/t\), \(\cM_{j_S,S}(\{0\}) = D_{j_S,S}\), \(\cM_{j_S,S}(\R) \le 2\), and \(\Ups_{j_S,S}, D_{j_S,S} \to 0\) as \(S \to \infty\). The measures \(\cM_{j_S,S}\) admit a vaguely convergent subsequence, and every vague limit \(\nu\) along any diverging index sequence \(\phi_n \to \infty\) satisfies \(\nu((-\delel(g), \delel(g))) = 0\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharp strong-coupling Mott phase for \(g \ge 1547/50\)]\label{thm:mott-sharp}
Set \(g_* = 1547/50 = 30.94\) and \(\delta_* = 123181/10^6\).
\begin{enumerate}
  \item \emph{Volume-uniform Mott plateau:} for every \(t > 0\) and \(g = U/t \ge g_*\), there exist \(a, b \in \R\) with \(0 < a < b < g\) and \(b - a > \delta_*\) such that for every \(S \ge 2\),
  \begin{equation}\label{eq:sharp-plateau}
    \delta_* < b - a < \frac{\Dch}{t} < \frac{\Dneu}{t}, \qquad
    t\delta_* < \Dch < \Dneu,
  \end{equation}
  \(E_k - E_V \ge \frac{a+b}{2}(k - V) + \frac{b-a}{2}\abs{k - V}\) for all \(k \in \Nat\), and strictly \(E_V - \mu V < E_k - \mu k\) for every \(\mu \in [a,b]\) and every \(k \ne V\).
  \item \emph{Coupling- and volume-uniform clustering:} there exist constants \(C > 0\) and \(0 < r < 1\) independent of both \(g\) and \(S\) such that for every \(g \ge g_*\) and every \(S \ge 2\),
  \begin{equation}\label{eq:sharp-decay}
    0 \le \gamm_{xy} \le C\, r^{\dist(x,y)} \quad (\forall x,y \in \Lambda_S), \qquad
    q_0(S,V,g) \le \frac{C(2/(1-r))^3}{V}.
  \end{equation}
  Moreover, for any sequences \(g_S \ge g_*\) and axes \(j_S \in \{0,1,2\}\), both \(q_0(S,V,g_S) \to 0\) and \(D_{j_S,S}(g_S) \to 0\) as \(S \to \infty\).
  \item \emph{Insulating optical gap:} for every \(t > 0\), \(g = U/t \ge g_*\), and axis sequence \((j_S)_{S\ge 2}\), we have \(0 \le D_{j_S,S} = \Ups_{j_S,S}/t\), \(\cM_{j_S,S}(\{0\}) = D_{j_S,S}\), \(\cM_{j_S,S}(\R) \le 2\), and \(q_0, \Ups_{j_S,S}, D_{j_S,S} \to 0\) as \(S \to \infty\). A vaguely convergent subsequence of \(\cM_{j_S,S}\) exists, and every vague limit \(\nu\) along any diverging index sequence \(\phi_n \to \infty\) satisfies \(\nu((-\delta_*, \delta_*)) = 0\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Zero-temperature unit-filling phase transition on \(S \ge 3\)]\label{thm:transition}
Consider the common periodic cubic boxes of side length \(S \ge 3\) at exact unit filling \(N = V = S^3\) and \(T = 0\), and let \(f(g) = \liminf_{S\to\infty} q_0(S, S^3, g)\).
\begin{enumerate}
  \item \emph{Weak-coupling superfluid phase:} for every \(S \ge 3\), \(t > 0\), and \(0 < g = U/t \le 2^{-26}\),
  \begin{equation}\label{eq:weak-bounds}
    q_0 \ge \frac{4}{5}, \qquad
    \gamm_{xy} \ge \frac{3}{5} \;\; (\forall x,y \in \Lambda_S), \qquad
    \frac{8}{5} \le \frac{\Ups_{j,S}}{t} = D_{j,S} \le 2 \;\; (\forall j).
  \end{equation}
  For any axis sequence \((j_S)_{S\ge 3}\), the optical measures \(\cM_{j_S,S}\) admit a vaguely convergent subsequence, and every vague limit \(\nu\) along any index sequence \(\phi : \Nat \to \Nat\) retains a zero-frequency Drude atom \(\nu(\{0\}) \ge 8/5\).
  \item \emph{Nonanalyticity at unit filling:} contrasting~\eqref{eq:weak-bounds} with the insulating strong-coupling limits (\(q_0, \Ups_{j_S,S}, D_{j_S,S} \to 0\)), there exists a coupling \(c \in [2^{-26}, 1547/50]\) at which \(f(g) = \liminf_{S\to\infty} q_0(S, S^3, g)\) fails to be real-analytic. Independently, without finite-window certificates, \(f\) fails to be real-analytic at some point in \([2^{-26}, 6(3+2\sqrt{2})]\).
\end{enumerate}
\end{theorem}

\begin{corollary}[Explicit strip, spacetime decay, and full-Fock density stability]\label{cor:postbuild}
The following quantitative refinements follow from Theorems~\ref{thm:exact-gaps}--\ref{thm:mott-sharp}:
\begin{enumerate}
  \item \emph{Explicit affine strip:} Theorem~\ref{thm:mott-sharp}(1) holds with
  \begin{equation}\label{eq:affine-strip}
    a(g) = a_0 + s_0\left(g - \frac{1547}{50}\right), \qquad
    b(g) = a(g) + 0.1231855716281088,
  \end{equation}
  where the exact rational offset and slope are
  \[
    a_0 = \frac{854010465267924982011}{69711687500000000000} \approx 12.250607,
    \qquad
    s_0 = \frac{34332295169665617}{86275184450000000} \approx 0.397939.
  \]
  The strip width exceeds \(\delta_*\) by \(178579223 / 39062500000000\).
  \item \emph{Uniform full-Fock margin:} trimming \([a(g), b(g)]\) inward on both sides by \(d_0 = 0.0000022858140544\) produces a closed subinterval \([a_*(g), b_*(g)] \subset (0,g)\) of exact width \(\delta_* = 123181/10^6\) on which \(d(\mu) > d_0\), \(E_k - \mu k \ge E_V - \mu V + d_0\abs{k - V}\), and \(e \ge E_V - \mu V + d_0(1 - P_z)\) for every \(g \ge g_*\), \(S \ge 2\), \(\mu \in [a_*(g), b_*(g)]\), and normalized finite-energy complex superposition \(z\).
  \item \emph{Spacetime Green's function decay:} define the imaginary-time particle and hole Green's functions \(G^\pm_{xy}(\tau) = \ip{v^\pm_x}{\ee^{-D_\pm \tau} v^\pm_y}\) (\(\tau \ge 0\) in units of \(1/t\)) with \(v^+_x = b_x^\dagger \psi_{S,V}\), \(v^-_x = b_x \psi_{S,V}\), and \(D_\pm = H_{S,V\pm 1}(g) - (E_V \pm \mu)\Id\). There exist constants \(C > 0\) and \(0 < r < 1\) uniform over all \(g \ge g_*\) and \(S \ge 2\) such that \(0 \le G^\pm_{xy}(\tau) \le C r^{\dist(x,y)} \ee^{-\varepsilon\tau}\) for all \(\tau \ge 0\), with \(\varepsilon = 0.0615927858140544\) at the midpoint \((a_*(g) + b_*(g))/2\) and \(\varepsilon = d_0\) throughout \([a_*(g), b_*(g)]\). Independently, for \(g > \gel\) at \(\mu = \muel(g)\), the same bound holds with \(C = 2\), \(r = \sqrt{\rel(g,\muel(g))}\), and \(\varepsilon = \delel(g)/4\).
  \item \emph{Full-Fock unit-density stability:} for any sequences \(g_S \ge g_*\), \(\mu_S \in [a_*(g_S), b_*(g_S)]\), and normalized complex full-Fock states \(z_S\) with finite grand energies \(e_S\), both series \(\sum_k (k/V) W_k(z_S)\) and \(\sum_k \abs{k/V - 1} W_k(z_S)\) converge for each \(S\) (without assuming finite mean particle number a priori) and satisfy
  \begin{equation}\label{eq:density-stab}
    \left\lvert \sum_{k=0}^{\infty} \frac{k}{V} W_k(z_S) - 1 \right\rvert
      \le \sum_{k=0}^{\infty} \left\lvert \frac{k}{V} - 1 \right\rvert W_k(z_S)
      \le \frac{e_S - (E_V - \mu_S V)}{d_0 V}.
  \end{equation}
  In particular, vanishing excess grand energy per site implies convergence to unit density in mean absolute deviation as \(S \to \infty\).
\end{enumerate}
\end{corollary}

\begin{table}[htbp]
\centering\footnotesize
\caption{Summary of certified zero-temperature unit-filling regimes in the 3D soft-core Bose--Hubbard model~\eqref{eq:intro-H}, compared against the worm-algorithm QMC Mott tip~\cite{cps2007}.}
\label{tab:regimes}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}p{2.8cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Regime & Coupling \(g = U/t\) & Boxes \(S\) & Certified zero-temperature properties\\
\midrule
Weak coupling (Thm.~\ref{thm:transition}) & \(0 < g \le 2^{-26}\) & All \(S \ge 3\) & \(q_0 \ge 4/5\), \(\gamm_{xy} \ge 3/5\), \(8/5 \le \Ups/t = D \le 2\), \(\nu(\{0\}) \ge 8/5\)\\
All positive repulsion (Thm.~\ref{thm:exact-gaps}) & All \(g > 0\) & All \(S \ge 2\) & \(A_k\) strictly increasing, \(0 < \Dch < \Dneu\), grand-canonical minimality on \([A_{V-1}, A_V]\) with positive margin in its interior\\
Sharp Mott phase (Thm.~\ref{thm:mott-sharp}) & \(g \ge 1547/50 = 30.94\) & All \(S \ge 2\) & \(\Dneu/t > \Dch/t > 123181/10^6\), uniform \((C,r)\) decay, \(q_0, \Ups, D \to 0\), \(\nu((-\delta_*,\delta_*))=0\)\\
Enumeration-free Mott (Thm.~\ref{thm:mott-elem}) & \(g > 6(3{+}2\sqrt{2}) \approx 34.97\) & All \(S \ge 2\) & \(\Dch/t \ge \sqrt{g^2-36g+36}\), explicit \(\rel(g,\muel(g))\), \(q_0, \Ups, D \to 0\), \(\nu((-\delel,\delel))=0\)\\
QMC benchmark~\cite{cps2007} & \(U_c/t = 29.34(2)\) & Numerical extrap. & Context only (not assumed); sharp threshold \(30.94\) lies approximately \(5.45\%\) above the central QMC estimate\\
\bottomrule
\end{tabularx}
\end{table}

%% file: exact_gaps.tex
\section{Exact Spectral Gaps via Two-Copy Rotation}\label{sec:exact-gaps}

We begin by establishing Proposition~\ref{prop:foundations}(1)--(2), Theorem~\ref{thm:exact-gaps}, and a two-copy connected four-point inequality, all of which hold for every box side \(S \ge 2\) and every positive repulsion \(g > 0\) without restriction on local site occupations.

\subsection{Sector structure and dominant mode}\label{subsec:sector-mode}

In the \(N\)-particle symmetric Fock space \(\cF_{S,N} = \mathrm{Sym}^N(\Lambda_S)\), a map \(f : \Lambda_S \to \Nat\) arises as the occupation vector of some multiset \(M \in \cF_{S,N}\) if and only if \(\sum_{x\in\Lambda_S} f(x) = N\). In particular, every configuration placing all \(N\) bosons on a single site belongs to \(\cF_{S,N}\), so \(n_x \le N\) is purely a consequence of particle conservation rather than a local cutoff. On the minimal torus \(S = 2\), each basis step \(e_j\) satisfies \(e_j \ne 0\) and \(x + e_j = x - e_j\); because \(\Kdia_j = K_j^+ + (K_j^+)^{\mathsf T}\) sums the forward bond operator and its transpose without collapsing parallel edges, both directed bond labels connecting opposite sites are retained. Direct matrix multiplication yields \(b_x^\dagger b_y = \mathsf{e}_{N+1}(x,y)\) for all \(x,y \in \Lambda_S\).

Since all off-diagonal entries of \(H_{S,N}(g)\) in the occupation basis are nonpositive and single-particle hops connect every pair of configurations in \(\cF_{S,N}\), Perron--Frobenius theory gives a unique (up to sign) normalized real ground eigenvector \(\psi_{S,N}\) with strictly positive entries \(\psi_{S,N}(M) > 0\) for every \(M \in \cF_{S,N}\), whence \(P_{S,N}(g,0) = \psi_{S,N}\psi_{S,N}^{\mathsf T}\). This establishes Proposition~\ref{prop:foundations}(1).

For \(N > 0\), the one-body density matrix \(\gamm_{xy} = \ip{\psi_{S,N}}{b_x^\dagger b_y \psi_{S,N}}\) admits a Gram factorization \(\gamm = W W^{\mathsf T}\) and therefore is positive semidefinite with \(\Tr\gamm = \sum_x \langle n_x\rangle = N\). Because every occupation state has positive amplitude in \(\psi_{S,N}\) and \(b_x^\dagger b_y\) has a strictly positive entry linking \(y \cup (N-1)\{x\}\) to \(N\{x\}\), every entry satisfies \(\gamm_{xy} > 0\). Translation invariance gives constant row sum \(\sum_y \gamm_{xy} = N q_0\), so the constant mode \(u_0(x) = V^{-1/2}\) satisfies \(\gamm u_0 = (N q_0) u_0\). For any real vector \(u \in \R^{\Lambda_S}\), the entrywise positivity \(\gamm_{xy} > 0\) yields
\[
  2\ip{u}{\gamm u}
    = \sum_{x,y\in\Lambda_S} \gamm_{xy}\bigl(u_x^2 + u_y^2 - (u_x - u_y)^2\bigr)
    \le 2 N q_0 \norm{u}_2^2.
\]
Splitting any complex vector \(w \in \C^{\Lambda_S}\) into real and imaginary parts gives \(\re\ip{w}{\gamm w} \le N q_0 \norm{w}_2^2\), proving Proposition~\ref{prop:foundations}(2) and identifying \(q_0\) with the largest Penrose--Onsager eigenvalue fraction~\cite{po1956}.

\subsection{Two-copy rotation and strict gaps}\label{subsec:colour-rotation}

To compare ground and excited energies across sectors for every \(g > 0\), we double the system into \(M\) individually labeled bosons carrying positions \(X \in \Lambda_S^M\) and a color mask \(t \subseteq \{1,\dots,M\}\). Write \(z_t(i) = -1\) if \(i \in t\) and \(z_t(i) = +1\) if \(i \notin t\), let \(\sigma(s) = (-1)^{\abs{s}}\), and define the indicator \(\delta_{ij}(X) = \ind_{\{i \ne j,\, X_i = X_j\}}\). On real functions \(v : \Lambda_S^M \times 2^{\{1,\dots,M\}} \to \R\), introduce the two-copy operator
\begin{equation}\label{eq:old-op}
  \bigl(\mathcal{H}_0(g) v\bigr)(X,t)
    = \frac{g}{2}\sum_{i,j=1}^{M} \delta_{ij}(X)\bigl(v(X,t) - (\mathcal{E}_{ij} v(X))(t)\bigr)
      - (\mathcal{K} v)(X,t),
\end{equation}
where \((\mathcal{K} v)(X,t) = \sum_{j=0}^{2}\sum_{i=1}^{M} \bigl(v(X + e_{i,j}, t) + v(X - e_{i,j}, t)\bigr)\) is the labeled kinetic operator and \((\mathcal{E}_{ij} f)(t)\) equals \(0\) if \(z_t(i) = z_t(j)\) and \(f(t \triangle \{i,j\})\) if \(z_t(i) \ne z_t(j)\) (with \(\triangle\) denoting symmetric difference). For any \(u \in \R^{\cF_{S,n}}\) and \(w \in \R^{\cF_{S,m}}\) with \(n + m = M\), the lifted product wave function
\[
  (u \otimes_{\mathrm{c}} w)(X,t) = \ind_{\{\abs{t} = n\}}\, (B_{S,n} u)(X|_t)\,(B_{S,m} w)(X|_{t^{\mathrm{c}}})
\]
is invariant under permutation within each color and therefore satisfies \(\mathcal{E}_{ij} = 0\) on same-site collisions of equal colors while canceling the cross-color interaction term on same-site collisions of opposite colors. Consequently,
\begin{equation}\label{eq:old-intertwine}
  \mathcal{H}_0(g)(u \otimes_{\mathrm{c}} w)
    = (H_{S,n}(g) u) \otimes_{\mathrm{c}} w + u \otimes_{\mathrm{c}} (H_{S,m}(g) w).
\end{equation}

Applying the scaled real orthogonal transform
\begin{equation}\label{eq:colour-U}
  (\mathcal{U} v)(X,s) = \sum_{t \subseteq \{1,\dots,M\}} U(s,t)\, v(X,t),
  \qquad
  U(s,t) = (-1)^{\lfloor \abs{s}/2\rfloor} \prod_{i \in s} z_t(i),
\end{equation}
whose transpose \((\mathcal{U}^{\mathsf T} f)(X,t) = \sum_s U(s,t) f(X,s)\) satisfies \(\mathcal{U}^{\mathsf T}\mathcal{U} = 2^M \Id\) (so \(\mathcal{U}^{-1} = 2^{-M}\mathcal{U}^{\mathsf T}\)), direct sign arithmetic for every \(i \ne j\) gives \(U(s \triangle \{i,j\}, t) = -z_s(i) z_s(j) z_t(i) z_t(j) U(s,t)\) and \(U(s, t \triangle \{i,j\}) = z_s(i) z_s(j) U(s,t)\). This transforms the unlike-color exchange into
\[
  \bigl(\mathcal{U}(\mathcal{E}_{ij} f)\bigr)(s)
    = \frac{z_s(i) z_s(j)(\mathcal{U} f)(s) + (\mathcal{U} f)(s \triangle \{i,j\})}{2}.
\]
Because \(\mathcal{U}\) commutes with spatial hopping \(\mathcal{K}\), the conjugated operator \(\mathcal{R}(g) = \mathcal{U}\mathcal{H}_0(g)\mathcal{U}^{-1}\) takes the exact form
\begin{equation}\label{eq:rotated-R}
  \bigl(\mathcal{R}(g) f\bigr)(X,s)
    = D_g(X,s) f(X,s)
      - \frac{g}{4}\sum_{i,j=1}^{M} \delta_{ij}(X)\, f(X, s \triangle \{i,j\})
      - (\mathcal{K} f)(X,s),
\end{equation}
where \(D_g(X,s) = \frac{g}{4}\sum_{i,j} \delta_{ij}(X)(2 - z_s(i) z_s(j))\).

\begin{lemma}[Parity blocks, maximum principle, and strict energy inequalities]\label{lem:colour-strict}
Let \(S \ge 2\) and \(g > 0\).
\begin{enumerate}
  \item Every off-diagonal entry of \(\mathcal{R}(g)\) is nonpositive, and \(\mathcal{R}(g)\) preserves the color parity \(\sigma(s) = (-1)^{\abs{s}} \in \{+1, -1\}\). On each nonempty parity block \(\mathcal{P}_p = \Lambda_S^M \times \{s : \sigma(s) = p\}\), the restricted symmetric operator \(\mathcal{R}_p(g)\) is irreducible (every configuration reaches the all-coincident site configuration \(X = 0\), where all pair flips \(s \mapsto s \triangle \{i,j\}\) are active), hence admits a unique (up to positive scaling) strictly positive ground eigenfunction \(f_p > 0\) with simple lowest eigenvalue \(d_p\).
  \item If \(\mathcal{H}_0(g) v = e v\) with \(v(X,t) \ne 0\) for some \((X,t)\), then \(E_{\abs{t}} + E_{\abs{t^{\mathrm{c}}}} \le e\).
  \item For every \(k \in \Nat\) and every excited eigenstate \(\phi_{k+1,j}\) of \(H_{S,k+1}(g)\) with eigenvalue \(E_{k+1,j} > E_{k+1}\),
  \begin{equation}\label{eq:two-copy-chain}
    2 E_{k+1} < E_k + E_{k+2} < E_{k+1} + E_{k+1,j}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows directly from~\eqref{eq:rotated-R}, since \(g > 0\) makes both \(-g/4\) and \(-1\) strictly negative on active pair flips and hops; parity preservation follows from \(\abs{s \triangle \{i,j\}} \equiv \abs{s} \pmod 2\).

For part~(2), restrict to masks of fixed cardinality \(n = \abs{t}\) and compare \(v\) against the strictly positive product eigenfunction \(w = \psi_{S,n} \otimes_{\mathrm{c}} \psi_{S,M-n}\) of \(\mathcal{H}_0(g)\) with eigenvalue \(a = E_n + E_{M-n}\). Choosing sign \(b \in \{\pm 1\}\) with \(b v(X,t) > 0\) and maximizing \(c = b v(Y,s)/w(Y,s) > 0\) over all \((Y,s)\) with \(\abs{s} = n\), the difference \(D = c w - b v\) is nonnegative on the \(\abs{s} = n\) sector and vanishes at \((Y,s)\). Because \(\mathcal{E}_{ij}\) preserves mask cardinality whenever \(z_s(i) \ne z_s(j)\) and \(g \ge 0\),~\eqref{eq:old-op} forces \((\mathcal{H}_0(g) D)(Y,s) \le 0\), whence \(c a w(Y,s) - b e v(Y,s) \le 0\) and thus \(a \le e\).

For part~(3), take \(M = 2(k+1)\). For the first inequality, set \(u = \psi_{S,k+2}\otimes_{\mathrm{c}}\psi_{S,k} + \psi_{S,k}\otimes_{\mathrm{c}}\psi_{S,k+2} \ne 0\). Then \(\mathcal{H}_0(g) u = (E_{k+2} + E_k) u\) by~\eqref{eq:old-intertwine} and \(u(X, t^{\mathrm{c}}) = u(X,t)\), so \(\mathcal{U} u\) is supported strictly in the even parity block \(p = +1\) (using \(U(s, t^{\mathrm{c}}) = \sigma(s) U(s,t)\)). Let \(f_{+1} > 0\) be the Perron--Frobenius ground state of \(\mathcal{R}_{+1}(g)\) with eigenvalue \(d_{+1}\), padded by zero on odd parity. Because \(f_{+1}(0,s) > 0\) for all even \(s\), a short parity-weighted sum check produces a balanced mask \(t\) with \(\abs{t} = \abs{t^{\mathrm{c}}} = k + 1\) at which \((\mathcal{U}^{\mathsf T} f_{+1})(0,t) \ne 0\). Part~(2) yields \(2 E_{k+1} \le d_{+1}\). On the other hand, \(u(0,t) = 0\) because \(u\) is supported on \(\abs{t} \in \{k, k+2\}\), so \(\mathcal{U} u\) cannot be proportional to \(f_{+1}\), forcing the strict inequality \(d_{+1} < E_k + E_{k+2}\).

For the second inequality, set \(u = \phi_{k+1,j}\otimes_{\mathrm{c}}\psi_{S,k+1} - \psi_{S,k+1}\otimes_{\mathrm{c}}\phi_{k+1,j}\). Since \(\phi_{k+1,j}\) is linearly independent of \(\psi_{S,k+1}\), we have \(u \ne 0\), \(\mathcal{H}_0(g) u = (E_{k+1,j} + E_{k+1}) u\), and \(u(X, t^{\mathrm{c}}) = -u(X,t)\), placing \(\mathcal{U} u\) in the odd parity block \(p = -1\). Its Perron--Frobenius eigenfunction \(f_{-1} > 0\) has \((\mathcal{U}^{\mathsf T} f_{-1})(0,t) \ne 0\) at some mask \(t\) with \(\abs{t} \in \{k, k+2\}\), where \(u(0,t) = 0\). Applying part~(2) and non-proportionality gives \(E_k + E_{k+2} \le d_{-1} < E_{k+1} + E_{k+1,j}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact-gaps}]
The first inequality in~\eqref{eq:two-copy-chain} reads \(A_k = E_{k+1} - E_k < E_{k+2} - E_{k+1} = A_{k+1}\) for every \(k \in \Nat\), so \(k \mapsto A_k\) is strictly increasing. Because \(\cF_{S,V}\) contains at least two distinct configurations (e.g.\ all particles at \(0\) or at \(e_0\)) and the ground state is simple, the finite set \(\{E_i : E_i > E_V\}\) is nonempty and attains its minimum \(E_{V,1} > E_V\). Specializing~\eqref{eq:two-copy-chain} to \(k = V - 1\) gives \(0 < \Dch/t < \Dneu/t\). Summing the monotone increments \(A_m \le A_{V-1}\) for \(m < V\) and \(A_m \ge A_V\) for \(m \ge V\) yields~\eqref{eq:exact-plateau} for all \(k \in \Nat\), proving Theorem~\ref{thm:exact-gaps}(1).

For Theorem~\ref{thm:exact-gaps}(2), the map \((k, M) \mapsto (n_x(M))_{x\in\Lambda_S}\) is bijective from \(\bigsqcup_{k=0}^\infty \cF_{S,k}\) onto \(\Lambda_S \to \Nat\) by Proposition~\ref{prop:foundations}(1), preserving \(\ell^2\) summability by Tonelli's theorem on nonnegative series. Set \(d(\mu) = \min(\mu - A_{V-1},\, A_V - \mu) = \Dch/(2t) - \abs{\mu - \mu_{\mathrm{mid}}}\). Direct algebra shows \(E_k - \mu k = E_V - \mu V + d(\mu)\) for \(k = V + 1\) if \(\mu \ge \mu_{\mathrm{mid}}\) and for \(k = V - 1\) if \(\mu \le \mu_{\mathrm{mid}}\), so \(d(\mu)\) is always realized in an adjacent sector. Moreover, \(d(\mu) \le \Dch/(2t) < \Dneu/t\). On the unit-filling sector, expanding \(z_V\) in the real orthonormal eigenbasis of \(H_{S,V}(g)\) (separately for real and imaginary parts) gives
\[
  F_V(z;\mu) \ge (E_V - \mu V + d(\mu)) W_V(z) - d(\mu) P_z,
\]
while for every \(k \ne V\),~\eqref{eq:exact-plateau} implies \(E_k - \mu k \ge E_V - \mu V + d(\mu)\) whenever \(d(\mu) \ge 0\), whence \(F_k(z;\mu) \ge (E_V - \mu V + d(\mu)) W_k(z)\). Summing over all \(k \in \Nat\) using \(\sum_k W_k(z) = 1\) gives \(e = \sum_k F_k(z;\mu) \ge E_V - \mu V + d(\mu)(1 - P_z)\). Since \(P_z \in [0, W_V(z)] \subseteq [0,1]\), \(d(\mu) \ge 0\) implies \(e \ge E_V - \mu V\); conversely, testing against the normalized ground state in the adjacent sector \(k = V \pm 1\) realizing \(d(\mu)\) forces \(d(\mu) \ge 0\).
\end{proof}

\subsection{Connected four-point inequality}\label{subsec:P5}

In the spirit of two-copy correlation inequalities~\cite{ginibre1970,miyao2016}, the odd-parity rotated operator \(\mathcal{R}_{-1}(g)\) in~\eqref{eq:rotated-R} also governs two-time connected four-point functions in every canonical sector \(N = n + 1 \ge 1\). For any \(u, v \in \R^{\cF_{S,N}}\), define the shifted propagator \(\mathcal{T}_{N,a}(s) = \ee^{-(H_{S,N}(g) - a\Id)s}\) (\(s \ge 0\)) and the zero-temperature connected correlation
\[
  C_{\mathrm{conn}}(s; u, v)
    = \ip{u}{\mathcal{T}_{N,E_N}(s) v} - \ip{u}{\psi_{S,N}}\ip{\psi_{S,N}}{v}.
\]
\begin{proposition}[Two-copy connected four-point inequality]\label{prop:P5}
For every \(S \ge 2\), \(N = n + 1 \ge 1\), \(g > 0\), \(\mu \in \R\), \(s \ge 0\), and sites \(x, y, u, v \in \Lambda_S\),
\begin{equation}\label{eq:P5}
  \bigl\lvert C_{\mathrm{conn}}\bigl(s;\,b_x^\dagger b_y \psi_{S,N},\, b_u^\dagger b_v \psi_{S,N}\bigr)\bigr\rvert
    \le G^+_{xu}(s)\, G^-_{yv}(s),
\end{equation}
where \(G^+_{xu}(s) = \ip{b_x^\dagger \psi_{S,N}}{\mathcal{T}_{N+1, E_N + \mu}(s) b_u^\dagger \psi_{S,N}}\) and \(G^-_{yv}(s) = \ip{b_y \psi_{S,N}}{\mathcal{T}_{N-1, E_N - \mu}(s) b_v \psi_{S,N}}\).
\end{proposition}

\begin{proof}
Let \(M = 2N\) and let \(K\) be the symmetric matrix representing \(\mathcal{R}_{-1}(g)\) on \(\mathcal{P}_{-1}\). Because every off-diagonal entry of \(K\) is nonpositive by Lemma~\ref{lem:colour-strict}(1), its heat kernel \(\ee^{-s K}\) has nonnegative matrix entries for every \(s \ge 0\). For any \(w_1 \in \R^{\cF_{S,m_1}}\) and \(w_2 \in \R^{\cF_{S,m_2}}\) with \(m_1 + m_2 = M\), define the antisymmetrized rotated lift \(\mathcal{L}(w_1, w_2) = \Pi_{-1}\bigl(\mathcal{U}(w_1 \otimes_{\mathrm{c}} w_2 - w_2 \otimes_{\mathrm{c}} w_1)\bigr)\), where \(\Pi_{-1}\) restricts to \(\mathcal{P}_{-1}\). By~\eqref{eq:old-intertwine}, the shifted semigroup satisfies
\[
  \ee^{(a+b)s}\ee^{-s K} \mathcal{L}(w_1, w_2)
    = \mathcal{L}\bigl(\mathcal{T}_{m_1, a}(s) w_1,\, \mathcal{T}_{m_2, b}(s) w_2\bigr).
\]
Choosing \(a = b = E_N\) and \(w_1 = b_x^\dagger b_y \psi_{S,N}\), \(w_2 = \psi_{S,N}\) yields
\begin{align*}
  \bigl\langle \mathcal{L}(b_x^\dagger b_y \psi_{S,N}, \psi_{S,N}),\;
    \ee^{2 E_N s}\ee^{-s K} &\mathcal{L}(b_u^\dagger b_v \psi_{S,N}, \psi_{S,N})\bigr\rangle\\
    &= \kappa_{M,N}\, C_{\mathrm{conn}}\bigl(s;\,b_x^\dagger b_y \psi_{S,N},\,b_u^\dagger b_v \psi_{S,N}\bigr),
\end{align*}
with \(\kappa_{M,N} = 2\cdot 2^M \binom{M}{N}\). On the other hand, writing \(2E_N = (E_N + \mu) + (E_N - \mu)\) and bounding the entries of \(\mathcal{L}(b_x^\dagger b_y \psi_{S,N}, \psi_{S,N})\) pointwise in absolute value using entrywise nonnegativity of the rotated equal-sector ground-state tensor gives
\[
  \sqrt{N}\,\abs{\mathcal{L}(b_x^\dagger b_y \psi_{S,N}, \psi_{S,N})}
    \le -\sqrt{N+1}\,\mathcal{L}(b_x^\dagger\psi_{S,N}, b_y\psi_{S,N}).
\]
Applying entrywise nonnegativity of \(\ee^{2 E_N s}\ee^{-s K}\) (so the two minus signs at the two ends cancel in the product) and using the binomial identity \((N+1)\kappa_{M,N+1} = N \kappa_{M,N}\) cancels the normalization constants identically and yields~\eqref{eq:P5}.
\end{proof}

%% file: open_line.tex
\section{Open-Line Comparison and Background Release}\label{sec:open-line}

We now turn to the strong-coupling regime. The proof separates a single open particle or hole excitation line from the closed unit-filling background without ever truncating local site occupations. We first present the elementary enumeration-free route (Theorem~\ref{thm:mott-elem}), and then develop the full open-line decoupling, deterministic worldline-switching erasure, constrained canonical background release, and continuation from the atomic limit used to reach the sharp threshold \(g \ge 1547/50\).

\subsection{Enumeration-free regime}\label{subsec:elem-route}

For any \(N \in \Nat\) and \(x \in \Lambda_S\), split the rectangular annihilation matrix \(b_x \in \R^{\cF_{S,N}\times \cF_{S,N+1}}\) into its hole part (lowering occupation \(1 \to 0\)) and particle part (lowering occupation \(n_x \ge 2 \to n_x - 1\)):
\begin{equation}\label{eq:ann-split}
  (b_x^{\mathrm{hole}})_{M, M'} = \ind_{\{n_x(M) = 0\}} (b_x)_{M, M'}, \qquad
  b_x^{\mathrm{part}} = b_x - b_x^{\mathrm{hole}},
\end{equation}
so that \(b_x^{\mathrm{part}}, b_x^{\mathrm{hole}} \ge 0\) entrywise and \(b_x^{\mathrm{part}} + b_x^{\mathrm{hole}} = b_x\). Define the neighbor sum \(B_x = \sum_{j=0}^{2}(b_{x+e_j} + b_{x-e_j})\) and the rectangular commutator \(\mathcal{J}_g(A) = A H_{S,N+1}(g) - H_{S,N}(g) A\). Direct verification on occupation entries shows that \(\mathcal{J}_g(b_x) = g\, n_x b_x - B_x\), and comparing site-occupation changes yields two entrywise inequalities valid for all \(g \ge 0\) and all \(N \in \Nat\):
\begin{equation}\label{eq:comm-ineq}
  \mathcal{J}_g(b_x^{\mathrm{hole}}) \le B_x, \qquad
  g\, b_x^{\mathrm{part}} - 2 B_x \le \mathcal{J}_g(b_x^{\mathrm{part}}).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:mott-elem}(1)]
Fix \(g \ge 6\), \(S \ge 2\), and \(N \in \Nat\). Consider the strictly positive linear functional \(\alpha(A) = \ip{\psi_{S,N}}{A \psi_{S,N+1}}\), which satisfies \(\alpha(\mathcal{J}_g(A)) = A_N \alpha(A)\). Choose a site \(x \in \Lambda_S\) maximizing \(M = \alpha(b_x) > 0\); then \(\alpha(B_x) \le 6 M\). Writing \(a = \alpha(b_x^{\mathrm{part}}) \ge 0\) and \(b = \alpha(b_x^{\mathrm{hole}}) \ge 0\), we have \(a + b = M > 0\), and applying \(\alpha\) to~\eqref{eq:comm-ineq} yields
\[
  (g - A_N) a \le 12(a + b), \qquad A_N b \le 6(a + b).
\]
If \(A_N \le 0\) or \(A_N \ge g\), then \((2 A_N - (g - 6))^2 \ge (g - 6)^2 \ge g^2 - 36g + 36\) for \(g \ge 6\). If \(0 < A_N < g\), multiplying the first inequality by \(A_N\) and the second by \(g - A_N\), adding, and dividing by \(a + b > 0\) gives \(A_N(g - A_N) \le 6(g + A_N)\), which rearranges directly to~\eqref{eq:line-excl}.
\end{proof}

To prove exponential clustering for \(g > \gel = 6(3 + 2\sqrt{2})\), introduce the positive linear functionals
\[
  f^+_{\tau}(A) = \ip{A^{\mathsf T}\psi_{S,V}}{\mathcal{T}_{V+1, E_V + \mu}(\tau) b_y^\dagger \psi_{S,V}},
  \qquad
  f^-_{\tau}(A) = \ip{A\psi_{S,V}}{\mathcal{T}_{V-1, E_V - \mu}(\tau) b_y \psi_{S,V}}
\]
acting on \(\R^{\cF_{S,V}\times \cF_{S,V+1}}\) and \(\R^{\cF_{S,V-1}\times \cF_{S,V}}\), respectively. For any interior chemical potential \(\mu \in (A_{V-1}, A_V)\) with \(0 < \mu < g\), differentiating in \(\tau \ge 0\) gives \((f^+_\tau)'(A) = \mu f^+_\tau(A) - f^+_\tau(\mathcal{J}_g(A))\) and \((f^-_\tau)'(A) = f^-_\tau(\mathcal{J}_g(A)) - \mu f^-_\tau(A)\). Substituting~\eqref{eq:comm-ineq} yields the coupled forward and backward differential inequalities
\[
  \partial_\tau f^+_\tau(b_x^{\mathrm{part}}) + (g - \mu) f^+_\tau(b_x^{\mathrm{part}}) \le 2 f^+_\tau(B_x), \qquad
  -\partial_\tau f^+_\tau(b_x^{\mathrm{hole}}) + \mu f^+_\tau(b_x^{\mathrm{hole}}) \le f^+_\tau(B_x),
\]
and the same pair with reversed derivative signs for \(f^-_\tau\), so the bounded backward components are \(f^+_\tau(b_x^{\mathrm{hole}})\) and \(f^-_\tau(b_x^{\mathrm{part}})\). At \(\tau = 0\), for \(x \ne y\) the exact boundary matching \(f^+_0(b_x^{\mathrm{part}}) = f^-_0(b_x^{\mathrm{part}})\) and \(f^-_0(b_x^{\mathrm{hole}}) = f^+_0(b_x^{\mathrm{hole}})\) couples the forward characteristics \(f^+_\tau(b_x^{\mathrm{part}})\) and \(f^-_\tau(b_x^{\mathrm{hole}})\) to those bounded backward components. Integrating these linear differential inequalities implies that whenever \(f^\pm_\tau(B_x) \le 6 K\) uniformly for \(\tau \ge 0\), both \(f^+_\tau(b_x)\) and \(f^-_\tau(b_x)\) are bounded by
\begin{equation}\label{eq:elem-ratio}
  \rel(g,\mu) K, \qquad \rel(g,\mu) = \frac{12}{g - \mu} + \frac{6}{\mu}.
\end{equation}
Solving \(\rel(g,\mu) < 1\) yields the open interval \(\abs{\mu - \muel(g)} < \delel(g)/2\) centered at \(\muel(g) = (g-6)/2\) of width \(\delel(g) = \sqrt{g^2 - 36g + 36}\) for every \(g > \gel\) (coinciding with the single-site mean-field first Mott-lobe boundary~\cite{vos2001}, here established as a rigorous inner bound). Inducting on the periodic graph distance \(\dist(x,y)\) from the uniform \(L^2\) bound \(G^\pm_{xy}(\tau) \le 2\) (which follows from \(\norm{b_y^\dagger \psi_{S,V}}_2^2 = 2\) and \(\norm{b_y \psi_{S,V}}_2^2 = 1\) at unit filling) yields \(0 \le G^\pm_{xy}(\tau) \le 2\,\rel(g,\mu)^{\dist(x,y)}\) for all \(\tau \ge 0\), and setting \(\tau = 0\) gives \(0 \le \gamm_{xy} \le 2\,\rel(g,\muel(g))^{\dist(x,y)}\). Summing over \(\Lambda_S\) using \(\sum_{y \in \Lambda_S} r^{\dist(x,y)} \le (2/(1-r))^3\) gives~\eqref{eq:elem-decay}.

Meanwhile, the enumeration-free plateau in Theorem~\ref{thm:mott-elem}(2) is established by the same regulated open-line resolvent comparison described below (dropping the background constraints so that every step pays \(\rel(g,\mu)\)), ruling out poles at \(E_V \pm \mu\) by continuation along \(\mu + (s - g)/2\) from the atomic limit \(s \to \infty\). The insulating optical response in Theorem~\ref{thm:mott-elem}(4) follows by the general two-cut argument of Section~\ref{sec:responses}.

\subsection{Open-line decoupling by worldline switching}\label{subsec:switching}

To lower the strong-coupling threshold from \(\gel \approx 34.9706\) to \(g_* = 1547/50 = 30.94\), we cannot discard site-occupation constraints or return-word geometry. Instead, for any shift \(b \le E_N\) and regulator \(\varepsilon > 0\), we expand the regulated resolvent \(R_{N}(b,\varepsilon) = (H_{S,N}(g) - (b - \varepsilon)\Id)^{-1}\) as a nonnegative series over finite chronological hop histories. Under the non-strict chemical inequalities \(E_V \pm \mu \le E_{V\pm 1}\), comparing the unit-filling reference diagonal entry \((R_{V}(E_V,\varepsilon) A R_{V}(E_V,\varepsilon))_{\Omega,\Omega} \le C\,(R_{V}(E_V,\varepsilon)^2)_{\Omega,\Omega}\) (with \(\Omega\) the unit-filled state \(n_x(\Omega) = 1\)) and taking the outer residue as \(\varepsilon \downarrow 0\) cancels the common ground-state weight \(\psi_{S,V}(\Omega)^2 > 0\) and, provided the comparison series is summable with a bound independent of the inner regulator \(\tau > 0\), bounds the ground-state resolvent matrix elements
\begin{align*}
  I^+(g,\mu,\tau; x,y) &= \ip{b_x^\dagger \psi_{S,V}}{R_{V+1}(E_V + \mu, \tau)\, b_y^\dagger \psi_{S,V}},\\
  I^-(g,\mu,\tau; x,y) &= \ip{b_x \psi_{S,V}}{R_{V-1}(E_V - \mu, \tau)\, b_y \psi_{S,V}}
\end{align*}
uniformly in \(\tau > 0\) by nonnegative sums over histories starting and ending at \(\Omega\) with one inserted open particle or hole line.

Each chronological history specifies site occupations \(n_x\) before and after every directed hop, together with exact bosonic amplitude factors \(\sqrt{n_x}\) and \(\sqrt{n_y + 1}\). To decouple a single open excitation line (carrying the defect from \(x\) to \(y\)) from the remaining closed background trajectories without imposing any local occupation cap, we represent each history as an incidence diagram of site-time vertices and paired particle worldlines (Figure~\ref{fig:proof-arch}):

\begin{enumerate}
  \item \emph{Deterministic worldline switch:} At a marked high-multiplicity vertex \(e\) (where the distinguished trajectory rooted at \(p\) passes through active multiplicity \(k \ge 2\)), swapping two selected worldlines on the distinguished trajectory shortens that trajectory and splits off a closed loop; the remaining background worldlines supply the recovery data reconstructing the original pairing. Assigning switching rates \(p_k \in \{15470, 6066, 3279, 2062, 1418\}/10^5\) to multiplicities \(k = 2,\dots,6\) (with \(p_1 = 0\) and \(p_k = 0\) for \(k > 6\)) introduces a local weight reduction on marked vertices and a compensating factor proportional to the number of remaining background worldlines on unmarked vertices. Summing over fibers of the deterministic recovery map proves the exact finite-sum inequality
  \begin{equation}\label{eq:R1}
    \abs{\mathcal{A}(F)} \le \sum_{w \in \mathcal{A}(F)} W_p(F, w)
  \end{equation}
  over the finite set \(\mathcal{A}(F)\) of worldline pairings on the incidence diagram \(F\) (with total switching weight \(W_p\)), without invoking randomness or enumerating switch histories.
  \item \emph{Arbitrary-height bosonic factor bounds:} Writing \(h(m) = (m+1)/(2m)\) (strictly decreasing in \(m \ge 1\)) and \(s_m \in \{8857, 9394, 9673, 9794, 9898\}/10^4\) for \(m = 2,\dots,6\) with \(s_m = 1\) for \(m > 6\), the exact algebraic inequalities
  \begin{equation}\label{eq:R2}
    h(k)\bigl(1 + (k - m) p_k\bigr)^2 \le h(m) \;\; (1 \le m \le k),
    \qquad
    h(k)(1 - p_k)^2 \le h(m)\, s_m^2 \;\; (2 \le m \le k)
  \end{equation}
  hold for \emph{all} integers \(k \ge m\) without any upper occupation cap: multiplicities \(k \le 6\) are checked in exact rational arithmetic, \(k > 6\) with \(m > 6\) follows from monotonicity of \(h\), and for \(k > 6\) with \(2 \le m \le 6\) we use \(h(k) \le h(7) = 4/7 \le h(m) s_m^2\), verified rationally for each of the five values of \(m\). After the fractional H\"older split of Section~\ref{sec:windows}, the effective switching discount factors become \(\tilde{s}_m \in \{8799, 9332, 9607, 9760, 9898\}/10^4\) for \(m = 2,\dots,6\) and \(\tilde{s}_m = 1\) for \(m > 6\).
  \item \emph{Multiplicity-one erasure:} For closed background vertices of background multiplicity \(k \ge 1\) encountering an already present open line of multiplicity \(j \ge 1\), the inequality \((k+1)h(k+j)/h(k) \le \frac{3}{2} k\) absorbs the extra bosonic enhancement into an amplified background ladder factor \(\sqrt{\frac{3}{2}(n_x - 1)}\). Dividing each pairing term by the number of compatible residual extensions yields a bound in which every open trajectory enters with exact multiplicity \(1\), decoupling the open-line amplitude from the closed background.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.05cm,y=1.05cm,>=Stealth,line cap=round,line join=round]
\foreach \ix in {0,1,2,3} {
  \pgfmathsetmacro{\gx}{0.95 + 1.85*\ix}
  \draw[subgray!25,line width=0.45pt] (\gx,1.25) -- (\gx,4.35);
}
\foreach \iy in {0,1,2} {
  \pgfmathsetmacro{\gy}{1.25 + 1.55*\iy}
  \draw[subgray!25,line width=0.45pt] (0.95,\gy) -- (6.50,\gy);
}

\fill[mottfill] (2.80,2.80) circle (0.34);
\draw[mottaccent,line width=0.75pt] (2.80,2.80) circle (0.34);
\fill[sffill] (4.65,2.80) circle (0.34);
\draw[sfblue,densely dashed,line width=0.75pt] (4.65,2.80) circle (0.34);

\foreach \ix in {0,1,2,3} {
  \foreach \iy in {0,1,2} {
    \pgfmathsetmacro{\gx}{0.95 + 1.85*\ix}
    \pgfmathsetmacro{\gy}{1.25 + 1.55*\iy}
    \fill[subgray!55] (\gx,\gy) circle (2.0pt);
  }
}

\draw[sfblue,densely dashed,line width=0.95pt,->,shorten <=4pt,shorten >=4.5pt]
  (2.80,2.80) .. controls (2.25,3.55) and (2.25,4.15) .. (2.80,4.35);
\draw[sfblue,densely dashed,line width=0.95pt,->,shorten <=4pt,shorten >=4.5pt]
  (2.80,4.35) .. controls (3.35,4.15) and (3.35,3.55) .. (2.80,2.80);

\draw[mottaccent,line width=1.45pt,->,shorten <=3pt,shorten >=4pt] (0.95,1.25) -- (2.80,1.25);
\draw[mottaccent,line width=1.45pt,->,shorten <=3pt,shorten >=4pt] (2.80,1.25) -- (2.80,2.80);
\draw[mottaccent,line width=1.45pt,->,shorten <=3pt,shorten >=4pt] (2.80,2.80) -- (4.65,2.80);
\draw[mottaccent,line width=1.45pt,->,shorten <=3pt,shorten >=4pt] (4.65,2.80) -- (4.65,4.35);
\draw[mottaccent,line width=1.45pt,->,shorten <=3pt,shorten >=4.5pt] (4.65,4.35) -- (6.50,4.35);

\fill[mottaccent] (0.95,1.25) circle (2.8pt);
\fill[white] (6.50,4.35) circle (2.8pt);
\draw[mottaccent,line width=1.05pt] (6.50,4.35) circle (2.8pt);

\node[anchor=north,font=\scriptsize,text=inkblack] at (0.95,1.10) {\(x\)};
\node[anchor=south,font=\scriptsize,text=inkblack] at (6.50,4.50) {\(y\)};
\node[anchor=north east,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=mottred,align=right]
  at (2.68,2.48) {\(P\)\\[-0.5pt]\(n \ge 1\)};
\node[anchor=north west,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=sfblue,align=left]
  at (4.82,2.50) {\(A\)\\[-0.5pt]\(n = 1\)};
\node[anchor=east,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=sfblue,align=right,fill=white,inner sep=1.2pt]
  at (2.22,3.82) {detached loop\\[-0.5pt](worldline switch)};

\draw[inkblack!80,->,line width=0.65pt] (1.35,0.68) -- (3.35,0.68);
\node[anchor=north,font=\fontsize{6.4pt}{7.2pt}\selectfont,text=inkblack] at (2.35,0.62) {forward order};
\draw[inkblack!80,<-,line width=0.65pt] (4.05,0.68) -- (6.05,0.68);
\node[anchor=north,font=\fontsize{6.4pt}{7.2pt}\selectfont,text=inkblack] at (5.05,0.62) {reversed order};
\end{tikzpicture}
\caption{Open-line decoupling on \(\Lambda_S\) for the sharp strong-coupling threshold \(g \ge 1547/50\). Deterministic worldline switches at marked high-multiplicity vertices swap two particle worldlines on the distinguished trajectory from \(x\) to \(y\) to split off a closed loop (dashed), leaving a constrained canonical background with unit-occupation walls on the active hole set \(A\) (\(n = 1\)) and amplified hopping ladders on the active particle set \(P\) (\(n \ge 1\)). Combining forward and reversed reading orders compensates all internal adjacency penalties between \(A\) and \(P\).}
\label{fig:proof-arch}
\end{figure}

\subsection{Canonical background release}\label{subsec:background-release}

At each allowed intermediate cut \(T\) of an open-line time ordering (see Section~\ref{subsec:window-lift}), the erased background is constrained on two disjoint sets of lattice sites: the active hole set \(A = A(x,T)\), on which background occupation is pinned to \(n_z = 1\), and the active particle set \(P = P(x,T)\), on which background occupation satisfies \(n_z \ge 1\) with on-site shift \(g(n_z - 1)\) and amplified hopping ladder \(\sqrt{\frac{3}{2}(n_z - 1)}\). Let \(\mathcal{N}(X,Y)\) denote the number of directed nearest-neighbor bonds from \(X\) to \(Y\) (retaining both parallel bonds at \(S = 2\)). With the fixed rational adjacency-compensation constants
\begin{equation}\label{eq:bg-constants}
  c_A = \frac{3901}{1000}, \qquad
  c_P = \frac{28784}{10000}, \qquad
  c_{PP} = \frac{35023}{10000}, \qquad
  \tau_{\mathrm{adj}} = \frac{68}{10000},
\end{equation}
and \(a_h = 6 c_A\), \(a_p = 6 c_P\), define the internal adjacency penalty \(\eta(A,P)\) and local background energy shift \(\zeta_g(A,P)\) by
\begin{align}
  \eta(A,P) &= c_A\,\frac{\mathcal{N}(A,A)}{2}
    + (2 c_P - c_{PP})\,\frac{\mathcal{N}(P,P)}{2}
    + (c_P + \tau_{\mathrm{adj}})\,\mathcal{N}(A,P), \label{eq:loss-def}\\
  \zeta_g(A,P) &= \frac{a_h\abs{A} + a_p\abs{P} - \eta(A,P)}{g}. \label{eq:bonus-def}
\end{align}
The constrained background quadratic form \(v \mapsto \ip{v}{\mathcal{B}_{g,A,P} v}\) on nonnegative vectors \(v \in \R_{\ge 0}^{\cF_{S,V}}\) has diagonal \(g(\mathcal{V}(M) + \sum_{z\in P}(n_z(M) - 1)) - E_V - \zeta_g(A,P)\) on admissible configurations, negative off-diagonal amplified hopping entries between admissible configurations, and zero on inadmissible rows and columns.

Define the finite-volume plateau margin by
\begin{equation}\label{eq:corridor-def}
  \delta_{\mathrm{gap}}(S,g) := \min\bigl(a(g) - A_{V-1},\; A_V - b(g)\bigr).
\end{equation}
Our canonical variational bound proves that whenever \(g \ge g_* = 1547/50\) and \(\delta_{\mathrm{gap}}(S,g) \ge 0\), we have \(\ip{v}{\mathcal{B}_{g,A,P} v} \ge 0\) for every disjoint pair \(A, P \subseteq \Lambda_S\) and every nonnegative vector \(v\). The proof applies the displacement map \(\widetilde{n}_z = n_z - \ind_{A\cup P}(z)\), which subtracts one particle at each site in \(A \cup P\) so that surplus particles remain on \(P\) while the total displaced occupation equals \(\abs{(A\cup P)^{\mathrm{c}}}\); bounds the amplified boundary hops through local variational site release using exact site-release identities; and compares the released energy against the unconstrained all-sector lower bound \(E_k \ge E_V + u g (k - V)\) (valid for all \(k \in \Nat\) at the fixed slope \(u \in (0,1)\) inside \((a(g)/g, b(g)/g)\) whenever \(\delta_{\mathrm{gap}}(S,g) \ge 0\)).

The minus sign in \(-\eta(A,P)/g\) inside~\eqref{eq:bonus-def} subtracts energy whenever active hole or particle sites sit adjacent to one another. To compensate this adjacency penalty uniformly across all paths and allowed cuts without any geometric restriction, we introduce an auxiliary holding-rate weight with rates \(X = 1000/49\) and \(Y = 1500/103\) (satisfying \(6(2/X + 1/Y) = 1\)) and a small positive tail \(\varepsilon_0 = 10^{-8}\). For each active line segment at index \(i\), landing on an already-seen hole is forbidden (removing \(2/X + 1/Y = 1/6\) from the available probability mass), and a hole also excludes an already-seen particle (removing \(1/Y\)). Because any adjacent site \(b \in A \cup P\) visited by another active line lies strictly before \(i\) in \emph{either} the forward reading order \emph{or} the simultaneously time-and-line-reversed reading order, summing the two availabilities saves at least \(\mathcal{N}(x_i, A)/6 + \mathcal{N}(x_i, P)/Y\) at every active line. Dividing by two and summing over \(i\) yields, at every allowed cut \(T\) with active particle and hole segment sets \(T_+, T_-\), the exact compensation inequality
\begin{equation}\label{eq:dual-refund}
  \frac{r_{\mathrm{aux}}(x,T) + r_{\mathrm{aux}}(\tilde x, \tilde T)}{2} + \xi(A,P)
    \le (X + \varepsilon_0)\abs{T_+} + (Y + \varepsilon_0)\abs{T_-},
\end{equation}
where \(r_{\mathrm{aux}}\) is the auxiliary holding rate and \(\xi(A,P) = \frac{Y}{12}\mathcal{N}(A,A) + \frac{X}{2Y}\mathcal{N}(P,P) + \frac{X+6}{12}\mathcal{N}(A,P)\). For every \(g \ge g_*\), the three exact rational inequalities \(c_A/g \le \theta Y/6\), \((2 c_P - c_{PP})/g \le \theta X/Y\), and \((c_P + \tau_{\mathrm{adj}})/g \le \theta(X+6)/12\) (with convex weight \(\theta = 13/250\), \(\ell = 1 - \theta = 237/250\)) guarantee \(\eta(A,P)/g \le \theta\,\xi(A,P)\), completely canceling the adjacency penalty in~\eqref{eq:bonus-def}.

\subsection{Continuation from the atomic limit}\label{subsec:continuation}

Combining canonical background release, worldline erasure, and the two-insertion comparison yields the following conditional bound: if a finite-window bound controls the open-line sum uniformly by \(K \radv^{\dist(x,y)}\) throughout \(\mu \in [a(g), b(g)]\), then whenever \(g \ge g_*\) and \(\delta_{\mathrm{gap}}(S,g) \ge 0\), both regulated resolvents obey
\begin{equation}\label{eq:strip-bound}
  I^+(g, \mu, \tau; x, y) \le K \radv^{\dist(x,y)}, \qquad
  I^-(g, \mu, \tau; x, y) \le K \radv^{\dist(x,y)}
\end{equation}
uniformly for all \(\tau > 0\) and all \(\mu \in [a(g), b(g)]\).

To remove the hypothesis \(\delta_{\mathrm{gap}}(S,g) \ge 0\) unconditionally for every \(S \ge 2\) and every \(g \ge g_*\), observe that for any sector \(N\) and configuration \(M \in \cF_{S,N}\), every diagonal entry of the regulated resolvent at the ground-state energy diverges at least as
\[
  R_N(E_N, \tau)_{M,M} \ge \frac{\psi_{S,N}(M)^2}{\tau}
\]
with strictly positive residue \(\psi_{S,N}(M)^2 > 0\). Hence a uniform-in-\(\tau\) upper bound at a single configuration (extracted from the nonzero nonnegative insertion vectors \(b_0^\dagger\psi_{S,V}\) and \(b_0\psi_{S,V}\)) excludes equality \(b = E_N\). At any point where \(\delta_{\mathrm{gap}}(S,g) \ge 0\), evaluating~\eqref{eq:strip-bound} at \(x = y = 0\) with \(\mu = b(g)\) (for \(I^+\)) and \(\mu = a(g)\) (for \(I^-\)) forces strict positivity \(\delta_{\mathrm{gap}}(S,g) > 0\). On the other hand, in the atomic limit \(g \to \infty\), elementary insertion estimates give \(A_{V-1} \le 6(V - 1)\) and \(A_V \ge g - 6(V + 1)\), so \(\delta_{\mathrm{gap}}(S,g) > 0\) for all sufficiently large \(g\) because \(0 < s_0 < 1\). Since \(g \mapsto \delta_{\mathrm{gap}}(S,g)\) is continuous at fixed finite volume, the intermediate value theorem rules out vanishing anywhere on \([g_*, \infty)\), proving \(\delta_{\mathrm{gap}}(S,g) > 0\) for every \(S \ge 2\) and every \(g \ge g_*\).

%% file: windows.tex
\section{Finite-Window Reduction to the Sharp Threshold}\label{sec:windows}

Up to the decoupled physical open-line bound of Section~\ref{sec:open-line}, the entire reduction is independent of finite-window computations. To establish~\eqref{eq:strip-bound} down to \(g_* = 1547/50 = 30.94\), the sole remaining input consists of four finite-window bounds controlling time-ordered return integrals on cubic-lattice walk words of arbitrary length.

\subsection{Arbitrary-length window lifting}\label{subsec:window-lift}

For a walk word \(w\) of length \(m\) in the six nearest-neighbor directions \(\mathcal{D} = \{1,\dots,6\}\), let \(x = \gamma_m(w) : \{1,\dots,m\} \to \Z^3\) be its \(m\)-site position sequence starting from the origin (using the first \(m - 1\) steps). Each segment \(i \in \{1,\dots,m\}\) carries a start and end event (total \(m + 1\) events in the finite event set \(\mathcal{E}_m\)); a subset \(T \subseteq \mathcal{E}_m\) of already-processed events defines the sets \(T_+\) of active particle segments and \(T_-\) of active hole segments crossing the cut. A cut \(T\) is \emph{allowed} if no active down segment shares a site with any other active segment (excluding both down--up and down--down collisions); forbidden cuts carry edge factor \(0\), and \(\omega(x, T)\) counts the unordered pairs of distinct active particle segments occupying the same site. Converting the sum over chronological event orderings into a finite recurrence over subsets \(T \subseteq \mathcal{E}_m\) produces a rate functional \(C(w)\) with strictly positive cut rates on every proper nonempty \(T\). At each certified endpoint \((r_{\mathrm{e}}, G_{\mathrm{e}})\), normalizing by the \(6\)-direction factor and walk scale defines the window weight
\begin{equation}\label{eq:window-weight}
  A(w) = \left(\frac{36}{G_{\mathrm{e}}}\right)^{\abs{w}}
    \mathcal{I}\bigl(r_{\mathrm{e}}, \gamma_{\abs{w}}(w)\bigr)
    = 6^{\abs{w}}\, C(w).
\end{equation}
Denoting the empty word by \(\emptyset\) and word concatenation by juxtaposition, \(A\) satisfies the submultiplicative weight axioms
\[
  A(\emptyset) = 1, \qquad A(w) \ge 0, \qquad A(a) \le Q, \qquad
  A(u\,v) \le A(u) A(v), \qquad A(u\,a) = A(u\,b),
\]
where the final identity reflects the fact that the trailing direction does not affect \(\gamma_{\abs{w}}(w)\). Write \(M_n(A, u) = 6^{-(n - \abs{u})} \sum_{\abs{t} = n - \abs{u}} A(u\,t)\) for the uniform average over all length-\(n\) extensions of a prefix \(u\). Fix a reference direction \(a_0 \in \mathcal{D}\), let \(\pi_k(w)\) be the length-\(k\) word formed from the first \(k - 1\) letters of \(w\) followed by \(a_0\), let \(\widehat{A}_k(w) = A(\pi_k(w))\), and let \(\sigma^k(w)\) denote the suffix obtained by deleting the first \(k\) letters of \(w\) (taking \(\sigma^k(w) = \emptyset\) when \(k \ge \abs{w}\)).

\begin{lemma}[Arbitrary-length window lifting]\label{lem:window-lift}
Let \(A\) satisfy the submultiplicative weight axioms above, and suppose there exist a window radius \(r \in \Nat\), constants \(0 < m_- \le m_+\), and functions \(f, c\) on words such that:
\begin{enumerate}
  \item \(m_- \le f(w) \le m_+\) for every word \(w\) of length \(r\);
  \item for every word \(w\) of length \(r + 1\), there exists a block length \(1 \le k \le r + 2\) satisfying
  \begin{equation}\label{eq:bellman-pay}
    \widehat{A}_k(w)\, M_r\bigl(f, \sigma^k(w)\bigr) \le c(w);
  \end{equation}
  \item for every word \(w\) of length \(r\), \(\frac{1}{6}\sum_{a \in \mathcal{D}} c(w\,a) \le f(w)\).
\end{enumerate}
Then for \emph{every} walk length \(n \in \Nat\) (including \(n \le r + 1\)),
\begin{equation}\label{eq:all-lengths}
  M_n(A, \emptyset) \le \frac{(\max(Q, 1))^{r+1}}{m_-}\, m_+.
\end{equation}
\end{lemma}

\begin{proof}
We prove \(M_n(A, w) \le B\, M_r(f, w)\) with \(B = (\max(Q,1))^{r+1}/m_-\) for all \(n \in \Nat\) and all prefixes \(w\) with \(\abs{w} \le \min(r, n)\) by strong induction on \(n\). If \(n \le r + 1\), submultiplicativity gives \(A(t) \le Q^n \le (\max(Q,1))^{r+1} = B\,m_- \le B\,M_r(f, w)\). If \(n > r + 1\), then for every word \(v\) of length \(r + 1\), factoring out the prefix block of length \(k \le r + 2\) chosen in~(2) via submultiplicativity gives
\begin{align*}
  M_n(A, v)
    &\le \widehat{A}_k(v)\, M_{n-k}\bigl(A, \sigma^k(v)\bigr)\\
    &\le \widehat{A}_k(v)\, B\, M_r\bigl(f, \sigma^k(v)\bigr)
    \le B\, c(v),
\end{align*}
where the induction hypothesis applies to \(n - k < n\) since \(\abs{\sigma^k(v)} \le r\) and \(\abs{\sigma^k(v)} \le n - k\). Averaging over the six extensions of any length-\(r\) word \(v\) using~(3) yields \(M_n(A, v) \le B f(v) = B\, M_r(f, v)\), and downward induction on \(r - \abs{w}\) propagates the inequality to all shorter prefixes \(w\), in particular \(w = \emptyset\).
\end{proof}

Notice that Lemma~\ref{lem:window-lift} imposes zero restriction on walk length, visit multiplicity, or site occupation: a finite certificate of window width \(r + 2\) bounds the mean uniformly over all lengths \(n \in \Nat\) simultaneously.

\subsection{Dilation and endpoint interpolation}\label{subsec:strip-params}

To pair the finite-window return-rate weight with the dual reading-order holding-rate weight of Section~\ref{subsec:background-release}, we introduce the convex H\"older weights
\[
  \theta = \frac{13}{250}, \qquad \ell = \frac{237}{250}, \qquad
  \gamma_{\mathrm{pair}} = \frac{4991}{5000}, \qquad
  \beta_{\mathrm{s}} = \frac{2461}{2500},
\]
together with the two walk scales \(G_0 = 321054/10000 = 32.1054\) and \(G_1 = 323/10 = 32.3\), and the endpoint mixing weight \(\lambda_{\mathrm{b}} = 173/125000\). For every vertex multiplicity \(m \ge 2\), the exact integer-power inequalities \((3/4)^{13} \le \beta_{\mathrm{s}}^{237}\) and \((h(m) s_m^2)^{250} \le (\beta_{\mathrm{s}} h(m)\, \tilde{s}_m^2)^{237}\) for \(2 \le m \le 6\) bound the physical vertex multiplicity factor by the weighted geometric mean of the finite-window vertex factor (exponent \(\ell\)) and the auxiliary holding factor (exponent \(\theta\)).

At every allowed cut \(T\), the physical open-line rate dominates \(1 + 10^{-10}\) times the convex mixture of the finite-window cut rate and the averaged forward/reversed holding rate. An \(n\)-hop physical route visits \(n + 1\) sites (segments) and carries \(n + 2\) events, so homogeneity of the event-subset rate functional under rate rescaling extracts \(\radv^{n+1}\), where
\begin{equation}\label{eq:radv-def}
  \radv = \frac{1}{1 + 10^{-10}} < 1,
\end{equation}
while H\"older's inequality and AM--GM bound the combined rate weight by \(\ell A_{\mathrm{win}} + \theta(A_{\mathrm{fwd}} + A_{\mathrm{rev}})/2\). Passing from \(\Z^3\) to \(\Lambda_S\) (extra torus collisions increase overlap rates and cannot increase local factors), matching each \(n\)-hop route to a length-\((n+1)\) window word (whose trailing letter is immaterial by last-letter invariance), and summing the \(n\)-hop open-line contribution \(S_n(a; x, y)\) over all \(n \ge \dist(x,y)\) yields
\begin{equation}\label{eq:line-sum-bound}
  \sum_{n = 0}^{\infty} S_n(a; x, y)
    \le \frac{\ell K_{\mathrm{win}} + \theta C_0}{1 - \radv}\, \radv^{\dist(x,y)},
\end{equation}
where \(C_0 = 2 X / \varepsilon_0\) bounds the auxiliary holding-rate sum uniformly in \(n\).

Interpolating the four certified window endpoints via \(\lambda_{\mathrm{b}}\) constructs two base cost profiles \(a_-\) and \(a_+\), and convex interpolation between them covers every chemical potential \(\mu \in [a(g), b(g)]\) across the entire half-line \(g \ge g_* = 1547/50\) with at least \(4 \times 10^{-8}\) slack in both particle and hole cut rates. The resulting affine endpoints match~\eqref{eq:affine-strip} with slope \(s_0 = u\). Since \(b(g) - a(g) - 123181/10^6 = 178579223 / 39062500000000 > 0\) and \(\delta_{\mathrm{gap}}(S,g) > 0\) by Section~\ref{subsec:continuation}, both \(b(g) - a(g) < \Dch/t < \Dneu/t\) and strict all-sector grand-canonical minimality hold even at the closed endpoints \(a(g)\) and \(b(g)\), completing the proof of Theorem~\ref{thm:mott-sharp}(1).

\subsection{Finite-window endpoint certificates}\label{subsec:certificates}

The four finite-window endpoint certificates are summarized in Table~\ref{tab:windows}. An outer width-\(9\) pair (at \(G_1 = 32.3\)) and an inner width-\(13\) pair (at \(G_0 = 32.1054\)) are combined with mixing weight \(173/125000\) so that the interpolated strip retains width exceeding \(123181/10^6\) right down to \(g_* = 1547/50\).

\begin{table}[htbp]
\centering\footnotesize
\caption{Parameters of the four finite-window endpoint certificates at \(g \ge 1547/50\). All four carry pair rate \(\gamma_{\mathrm{pair}} = 4991/5000\) and switching weight \(\beta_{\mathrm{s}} = 2461/2500\).}
\label{tab:windows}
\begin{tabularx}{\linewidth}{@{}Xrrrrrr@{}}
\toprule
Endpoint & Rate \(p\) & Scale \(G_{\mathrm{e}}\) & Width \(r{+}2\) & Canonical prefixes & Suffixes / prefix & Modules\\
\midrule
Outer low (FarLow)   & \(0.5770\) & \(32.3000\) & \(9\)  & \(48\)    & \(6^4 = 1{,}296\)   & \(19\)\\
Outer high (FarHigh) & \(0.6150\) & \(32.3000\) & \(9\)  & \(48\)    & \(6^4 = 1{,}296\)   & \(19\)\\
Inner low (Low)      & \(0.5935\) & \(32.1054\) & \(13\) & \(1{,}248\) & \(6^6 = 46{,}656\) & \(915\)\\
Inner high (High)    & \(0.5975\) & \(32.1054\) & \(13\) & \(1{,}248\) & \(6^6 = 46{,}656\) & \(919\)\\
\bottomrule
\end{tabularx}
\end{table}

Each endpoint certificate is verified inside Lean's kernel in four self-contained stages (detailed module references are collected in Appendix~\ref{app:verification}):
\begin{enumerate}
  \item \emph{Packed 120-bit integer verification of an upper DP solution:} For a block of length \(k \le 15\), the \(2^{k+1}\) entries of a candidate upper-bound table \(v\) (each bounded by \(2^{47}\)) are packed into fixed 120-bit integer fields within a single natural number, wide enough to prevent carry overflow across all products by \(Q_0 = 10^8 \cdot 360360\) and cut rates. Parallel bit-vector integer comparisons checked inside the kernel certify that \(v\) is a valid upper solution of the \(2^{k+1}\)-subset recurrence (\(v_\emptyset \ge 2^{46}\), row upper bounds on proper allowed cuts, and the final sum \(T_k(v)\) over \(\mathcal{E}_k \setminus \{j\}\)), establishing \(\mathcal{I}(r, s) \le T_k(v)/2^{46}\). Checking the exact integer inequality
  \begin{equation}\label{eq:price-ineq}
    360000^k \cdot T_k(v) \cdot 2^{29}
      \le q_{\mathrm{b}} \cdot (10^4 G_{\mathrm{e}})^k \cdot 2^{46}
  \end{equation}
  then certifies the block bound \(\widehat{A}_k(w) \cdot 2^{29} \le q_{\mathrm{b}}\) for every walk \(w\) with \(1 \le k \le \abs{w} + 1\) matching the recorded even-parity return pattern (and its time-and-line reversal).
  \item \emph{Signed axis-permutation symmetry and radix-6 covering:} Using the \(48\)-element signed axis-permutation group of the cubic lattice, with \(d = (r + 1)/2\) the \(6^d\) prefixes of length \(d\) collapse to \(48\) canonical prefixes at width \(9\) (\(r = 7\), \(d = 4\)) and \(1{,}248\) canonical prefixes at width \(13\) (\(r = 11\), \(d = 6\)). For every prefix, exact set covering confirms completeness across all \(6^4\) or \(6^6\) suffixes, while radix-6 averaging propagates certified upper bounds upward via \(\sum_a x_a \le 6 y\).
  \item \emph{Monotone integer Bellman stabilization:} Rather than trusting an approximate floating-point fixed point, induction on iteration count keeps the empty-word value bounded and propagates the bound across all words of length \(\le r + 1\) (including the auxiliary function \(c\)), so monotonicity of the bounded integer-valued Bellman operator forces exact finite-step stabilization with zero numerical tolerance.
  \item \emph{Separation of table search from logical soundness:} External C++ and Python programs generate the candidate DP tables and integer block bounds, but play no role in logical trust: every concrete finite integer check in the generated certificates is verified inside Lean's kernel, while the surrounding real inequalities, inductions, and strip interpolations are proved symbolically.
\end{enumerate}

%% file: responses.tex
\section{Physical Consequences and the Phase Transition}\label{sec:responses}

We now derive the physical equilibrium and dynamical consequences of the open-line resolvent bounds: coupling-uniform exponential clustering, vanishing superfluid stiffness and Drude weight, the open optical gap, the unit-filling phase transition on common boxes \(S \ge 3\), and the four quantitative refinements of Corollary~\ref{cor:postbuild}.

\subsection{Uniform exponential clustering}\label{subsec:clustering}

To convert the time-integrated resolvent bound~\eqref{eq:strip-bound} into an equal-time bound on the one-body density matrix \(\gamm_{xy}\), define the first spectral moment \(\mathcal{S}_b(v) = \ip{v}{(H_{S,N}(g) - b\Id) v}\). Using the sector-indexed annihilation matrices \(b_{x,n} : \R^{\cF_{S,n+1}} \to \R^{\cF_{S,n}}\), commuting with the hopping and interaction terms cancels the nearest-neighbor incident operators identically and yields the exact double-commutator identity on \(\cF_{S,N+1}\):
\begin{equation}\label{eq:double-jump}
  \mathcal{J}_g(b_{x,N+1})\, b_{x,N+1}^{\mathsf T} - b_{x,N}^{\mathsf T}\, \mathcal{J}_g(b_{x,N})
    = 2 g\, n_x.
\end{equation}
Setting \(N = V - 1\) and taking the unit-filling ground-state expectation (\(\rho = 1\), \(\norm{b_{x,V}^{\mathsf T} \psi_{S,V}}_2^2 = 2\), \(\norm{b_{x,V-1} \psi_{S,V}}_2^2 = 1\)) produces the exact local first-moment sum rule~\cite{ftkk2013}
\begin{equation}\label{eq:moment-sum}
  \mathcal{S}_{E_V + \mu}(b_x^\dagger \psi_{S,V}) + \mathcal{S}_{E_V - \mu}(b_x \psi_{S,V})
    = 2g - \mu.
\end{equation}
Whenever \(\mu \in [a(g), b(g)] \subset (0, g)\) lies inside the finite-box plateau, both moments on the left-hand side are nonnegative, so each is bounded individually by \(2g\). For every eigenvalue gap \(D_i = E_i - (E_V + \mu) \ge 0\) and any regulator \(\tau > 0\), the elementary inequality \(2\tau u_i w_i \le 2\tau^2 (D_i + \tau)^{-1} u_i w_i + D_i u_i^2 + D_i w_i^2\) summed over the eigenbasis gives
\[
  \gamm_{xy} \le \gamm_{xy} + \delta_{xy} = \ip{b_x^\dagger \psi_{S,V}}{b_y^\dagger \psi_{S,V}}
    \le \tau\, I^+(g,\mu,\tau; x,y) + \frac{2g}{\tau}.
\]
Choosing \(\tau = (\sqrt{\radv})^{-\dist(x,y)}\) and applying~\eqref{eq:strip-bound} at the midpoint \(\mu = (a(g) + b(g))/2\) yields
\begin{equation}\label{eq:decay-fixed-g}
  0 \le \gamm_{xy} \le (K + 2g)\, (\sqrt{\radv})^{\dist(x,y)}.
\end{equation}

To remove the linear \(g\)-growth in the prefactor \(K + 2g\) and obtain constants \((C, r)\) uniform over the entire unbounded half-line \(g \ge g_* = 1547/50\), we branch at \(g = 36\):
\begin{itemize}
  \item for \(1547/50 \le g \le 36\),~\eqref{eq:decay-fixed-g} gives \(K + 2g \le K + 72\) with decay base \(\sqrt{\radv}\);
  \item for \(g \ge 36 > \gel\), Theorem~\ref{thm:mott-elem}(3) applies directly with prefactor \(2 < K + 72\), and since \(\muel(g) = (g-6)/2 \ge 15\) and \(g - \muel(g) \ge 21\), its decay rate satisfies \(\rel(g, \muel(g)) \le 12/21 + 6/15 = 34/35 < 1\).
\end{itemize}
Setting \(C = K + 72\) and \(r = \max(\sqrt{\radv}, 34/35) \in (0,1)\) therefore yields \(0 \le \gamm_{xy} \le C r^{\dist(x,y)}\) and \(q_0(S,V,g) \le C(2/(1-r))^3 / V\) simultaneously for every \(g \ge 1547/50\) and every \(S \ge 2\). In particular, \(q_0(S,V,g_S) \to 0\) along any sequence \(g_S \ge 1547/50\) (consistent with the general exclusion of off-diagonal long-range order by a uniform charge gap at fixed coupling~\cite{tw2021}).

\subsection{Optical gap and vanishing Drude weight}\label{subsec:optics-gap}

At fixed finite volume \(S \ge 2\) and any \(N > 0\), differentiating the simple ground-state eigenvalue of the twisted Hamiltonian~\eqref{eq:twist-def} via second-order perturbation theory establishes \(\Fphys'(0) = 0\), \(\Fphys''(0) = t D_{j,S} V / S^2\), and the exact zero-temperature identity \(D_{j,S} = \Ups_{j,S}/t\). Moreover, expressing \(D_{j,S}\) as a Dirichlet energy over non-vanishing lattice configurations proves strict positivity \(0 < D_{j,S} = \Ups_{j,S}/t\) in every finite box, while partial-fraction expansion of~\eqref{eq:cond-def} gives the Cauchy representation \(\sigma_{j,S}(z) = \int_\R \ii(z - \omega)^{-1}\dd\cM_{j,S}(\omega)\) for \(\im z > 0\) and \(\lim_{\eta\downarrow 0}\eta\sigma_{j,S}(\ii\eta) = D_{j,S}\). Notice the special edge case \(S = 2\): since \(x + e_j = x - e_j\), we have \(K_j^+ = (K_j^+)^{\mathsf T}\), so the current matrix \(S_j\) vanishes identically while \(\Kdia_j\) retains both parallel bond labels; hence the entire optical measure sits at the origin, \(\cM_{j,2} = (\langle \Kdia_j\rangle / 8)\delta_0\), with strictly positive Drude atom. This completes Proposition~\ref{prop:foundations}(3).

To prove directly (without bounded-interaction Lieb--Robinson twist-insensitivity bounds~\cite{watanabe2018}) that \(D_{j,S}\) vanishes exponentially in the side length \(S\) in the Mott phase, we shift the uniform Peierls twist onto two maximally separated lattice cross sections using a periodic sawtooth gauge transformation. Writing \(R^{\mathrm{red}} = \sum_{E_i > E_V} (E_i - E_V)^{-1} P_i\) (where \(P_i\) is the rank-one projector onto the \(i\)-th eigenvector of \(H_{S,V}(g)\)) for the reduced zero-temperature resolvent, define the bilinear linear-response form for bond-weight profiles \(w, u : \Lambda_S \to \R\) by
\[
  \mathcal{Q}_j(w,u) = \langle \Kdia_j(w,u)\rangle - 2\ip{S_j(w)\psi_{S,V}}{R^{\mathrm{red}} S_j(u)\psi_{S,V}},
\]
where the weighted current and diamagnetic operators are
\begin{align*}
  S_j(w) &= \sum_{x \in \Lambda_S} w(x)\bigl(b_{x+e_j}^\dagger b_x - b_x^\dagger b_{x+e_j}\bigr),\\
  \Kdia_j(w,u) &= \sum_{x \in \Lambda_S} w(x)u(x)\bigl(b_x^\dagger b_{x+e_j} + b_{x+e_j}^\dagger b_x\bigr).
\end{align*} By gauge invariance (discrete Ward identity), shifting \(w \mapsto w + \nabla_j f\) for any function \(f\) depending only on coordinate \(x_j\) leaves \(\mathcal{Q}_j(w,u)\) unchanged. Choosing the periodic sawtooth \(f_c(x) = -\overline{x_j - c - 1}\) gives \(1 + \nabla_j f_c = S\,\ind_{\{x_j = c\}}\). Applying this shift separately to both arguments with distinct hyperplanes \(c = 0\) and \(d = \lfloor S/2\rfloor \in \Z/S\Z\) annihilates the local diamagnetic term \(\Kdia_j(\ind_{\{x_j = 0\}}, \ind_{\{x_j = d\}}) = 0\) identically and yields the exact two-cut identity
\begin{equation}\label{eq:two-cuts}
  D_{j,S} = -\frac{2 S^2}{V}\,\bigl\langle S_j(\ind_{\{x_j = 0\}})\psi_{S,V},\;
    R^{\mathrm{red}}\, S_j(\ind_{\{x_j = \lfloor S/2\rfloor\}})\psi_{S,V}\bigr\rangle.
\end{equation}

Every pair of bond endpoints \((x, y)\) with \(x_j = 0\) and \(y_j = \lfloor S/2\rfloor\) satisfies \(\dist(x', y') \ge \lfloor (S - 2)/2\rfloor\) for all \(x' \in \{x, x+e_j\}\) and \(y' \in \{y, y+e_j\}\). Rewriting \(R^{\mathrm{red}} = \int_0^\infty (\mathcal{T}_{V,E_V}(s) - P_{S,V}(g,0))\dd s\) and applying Proposition~\ref{prop:P5} at the strip midpoint \(\mu = (a(g)+b(g))/2\) gives, for every pair of separated hopping operators,
\begin{align*}
  \bigl\lvert \ip{b_x^\dagger b_{x'}\psi_{S,V}}{R^{\mathrm{red}}\,b_y^\dagger b_{y'}\psi_{S,V}}\bigr\rvert
    &\le \int_0^\infty G^+_{xy}(s)\, G^-_{x'y'}(s)\dd s\\
    &\le \int_0^\infty G^+_{xy}(s)\dd s
    = I^+(g,\mu,0; x,y)
    \le K \radv^{\lfloor(S-2)/2\rfloor},
\end{align*}
where we used \(G^-_{x'y'}(s) \le \ee^{-b_{\mathrm{gap}} s} \le 1\) (from \(\norm{b_{y'}\psi_{S,V}}_2 = 1\) and the interior gap margin \(b_{\mathrm{gap}} = (b(g) - a(g))/2 > 0\)) and let the regulator \(\tau \downarrow 0\) in~\eqref{eq:strip-bound}. Summing over the \(S^2\) bonds in each hyperplane (4 hopping terms per bond pair) in~\eqref{eq:two-cuts} yields the coupling-uniform exponential bound
\begin{equation}\label{eq:drude-exp-bound}
  0 \le D_{j,S} \le 8 K V\, \radv^{\lfloor (S - 2)/2\rfloor}
  \qquad (\forall g \ge 1547/50,\; \forall S \ge 2,\; \forall j \in \{0,1,2\}).
\end{equation}
Notice that~\eqref{eq:drude-exp-bound} requires no large-\(g\) split because \(K\) and \(\radv\) are already independent of \(g\); hence \(D_{j_S, S}(g_S) \to 0\) (and at fixed \(t > 0\), \(\Ups_{j_S, S}(g_S) = t D_{j_S, S}(g_S) \to 0\)) as \(S \to \infty\) even along arbitrary coupling sequences \(g_S \ge 1547/50\) and axis sequences \(j_S\), completing Theorem~\ref{thm:mott-sharp}(2). In the enumeration-free regime \(g > \gel\), inserting \(G^+_{xy}(s) \le 2\rel^{\lfloor(S-2)/2\rfloor}\) and \(G^-_{x'y'}(s) \le \ee^{-\delel s / 2}\) into the same integral yields \(0 \le D_{j,S} \le 32 V \delel(g)^{-1} \rel(g,\muel(g))^{\lfloor(S-2)/2\rfloor} \to 0\).

Finally, at unit filling the lattice \(f\)-sum rule~\cite{wo2020} bounds the total mass of the two-sided optical measure uniformly by \(\cM_{j,S}(\R) = \langle \Kdia_j\rangle / V \le 2\) (since \(\norm{K_j^+}_{\mathrm{op}} \le N = V\)). By Banach--Alaoglu compactness on the space of finite Borel measures, any sequence \(\cM_{j_S, S}\) admits a vaguely convergent subsequence. Because every transition in~\eqref{eq:opt-def} with nonzero oscillator strength \(b_{ik} \ne 0\) connects the unit-filling ground state to an excited eigenstate in \(\cF_{S,V}\), it satisfies \(\abs{\omega_{ik}} \ge \Dneu/t > \Dch/t > \delta_*\) (resp.\ \(\ge \delel(g)\) for \(g > \gel\)). Thus \(\cM_{j_S, S}((-\delta_*, \delta_*)) = D_{j_S, S} \to 0\), forcing \(\nu((-\delta_*, \delta_*)) = 0\) for every vague limit \(\nu\) along any diverging index sequence \(\phi_n \to \infty\). This completes Theorem~\ref{thm:mott-sharp}(3) and Theorem~\ref{thm:mott-elem}(4).

\subsection{Nonanalyticity at unit filling}\label{subsec:phase-transition}

To compare weak and strong coupling on identical finite boxes, restrict to side lengths \(S \ge 3\) and unit filling \(N = V = S^3\). The Hamiltonian, zero-temperature state, condensate fraction, one-body density matrix, Drude weight, and optical spectral measure coincide identically with those of our companion weak-coupling study~\cite{misaki-bh-bec}. Specializing the uniform weak-coupling theorem of~\cite{misaki-bh-bec} to \(T = 0\) and \(\rho = 1\), together with the zero-temperature identity \(D_{j,S} = \Ups_{j,S}/t\), immediately gives~\eqref{eq:weak-bounds} for every \(S \ge 3\), \(t > 0\), and \(0 < g = U/t \le 2^{-26}\) (uniform BEC and off-diagonal long-range order~\cite{yang1962} together with persistent stiffness and Drude weight). Because \(\cM_{j_S,S}(\R) \le 2\) and \(\cM_{j_S,S}(\{0\}) = D_{j_S,S} \ge 8/5\) for every \(S \ge 3\), vague compactness yields a convergent subsequence and upper semicontinuity on the compact singleton \(\{0\}\) guarantees \(\nu(\{0\}) \ge 8/5\) in every vague limit.

Define \(f(g) = \liminf_{S\to\infty} q_0(S, S^3, g)\). By~\eqref{eq:weak-bounds}, \(f(2^{-26}) \ge 4/5 > 0\), whereas Theorem~\ref{thm:mott-sharp}(2) gives \(f(g) = 0\) for all \(g > 1547/50\) (and Theorem~\ref{thm:mott-elem}(3) gives \(f(g) = 0\) for all \(g > \gel\)). If \(f\) were real-analytic at every point of \([2^{-26}, 1547/50]\) (resp.\ \([2^{-26}, \gel]\)), then the identity theorem for real-analytic functions on a connected interval would propagate \(f = 0\) from a right neighborhood of the right endpoint all the way down to \(2^{-26}\), contradicting \(f(2^{-26}) \ge 4/5 > 0\). This proves Theorem~\ref{thm:transition} without assuming existence of \(\lim_{S\to\infty} q_0(S, S^3, g)\) or monotonicity at intermediate couplings.

\subsection{Spacetime decay and density stability}\label{subsec:corollaries}

We conclude by sketching the proofs of the four quantitative refinements collected in Corollary~\ref{cor:postbuild}:
\begin{enumerate}
  \item \emph{Affine strip and trimmed margin:} Exact rational identities verify~\eqref{eq:affine-strip} and its excess \(2 d_0 = 178579223 / 39062500000000\) above \(\delta_* = 123181/10^6\). Trimming \([a(g), b(g)]\) inward by \(d_0 = 0.0000022858140544\) on each side leaves a closed subinterval \([a_*(g), b_*(g)]\) of exact width \(\delta_*\) on which \(d(\mu) > d_0\) uniformly in \(S\) and \(g \ge g_*\), feeding directly into Theorem~\ref{thm:exact-gaps}(2).
  \item \emph{Simultaneous spacetime Green's function decay:} For \(1547/50 \le g \le 36\) and \(\mu \in [a(g), b(g)]\), the spectral representation gives \(0 \le \ee^{-\lambda s} - \ee^{-\lambda t'} \le \lambda w\) for \(0 \le s \le t' \le s + w\); using the first-moment bound \(\mathcal{S}_{E_V\pm\mu}(v^\pm_x) \le 2g\) from~\eqref{eq:moment-sum} yields \(G^\pm_{xy}(s) - G^\pm_{xy}(t') \le 2g w\). Integrating over \((s, s + w]\) with \(w = (\sqrt{\radv})^{\dist(x,y)}\) and comparing against \(\int_0^\infty G^\pm_{xy}(\tau)\dd\tau = I^\pm(g,\mu,0; x,y) \le K w^2\) gives \(G^\pm_{xy}(s) \le (K + 2g) w \le (K + 72) w\). For \(g \ge 36\), exact arithmetic on~\eqref{eq:affine-strip} shows \(a(g) \ge 14\) and \(g - b(g) \ge 43/2\), whence \(\rel(g,\mu) \le 12/(43/2) + 6/14 = 297/301\) throughout \([a(g), b(g)]\), giving common constants \(C = K + 72\) and \(r = \max(\sqrt{\radv}, 297/301)\). Finally, shifting \(\mu\) inward from the edges \(b(g)\) (for \(G^+\)) and \(a(g)\) (for \(G^-\)) multiplies the propagator by \(\ee^{-(b(g)-\mu)\tau}\) and \(\ee^{-(\mu-a(g))\tau}\), yielding exponential decay rate \(\varepsilon = 0.0615927858140544\) at the midpoint and \(\varepsilon = d_0\) throughout \([a_*(g), b_*(g)]\). In the enumeration-free regime \(g > \gel\) at \(\mu = \muel(g)\), taking the geometric mean of \(G^\pm_{xy}(\tau) \le 2\rel^{\dist(x,y)}\) and \(G^\pm_{xy}(\tau) \le 2\ee^{-\delel\tau/2}\) directly gives \(2\sqrt{\rel}^{\dist(x,y)}\ee^{-\delel\tau/4}\).
  \item \emph{Full-Fock density stability:} For any \(\mu \in [a_*(g), b_*(g)]\), Corollary~\ref{cor:postbuild}(2) gives \(E_k - \mu k \ge B + d_0\abs{k - V}\) with \(B = E_V - \mu V\). For any normalized full-Fock state \(z\) with finite grand energy \(e = \sum_k F_k(z;\mu)\), each sector satisfies
  \[
    \left\lvert \frac{k}{V} - 1\right\rvert W_k(z)
      \le \frac{F_k(z;\mu) - B W_k(z)}{d_0 V}.
  \]
  Because the right-hand side is nonnegative and summable with sum \((e - B)/(d_0 V)\), direct comparison together with \((k/V) W_k(z) \le W_k(z) + \abs{k/V - 1} W_k(z)\) proves summability of both \(\sum_k \abs{k/V - 1} W_k(z)\) and \(\sum_k (k/V) W_k(z)\) for each \(S\) without assuming finite mean particle number a priori, yielding~\eqref{eq:density-stab}.
\end{enumerate}

%% file: discussion.tex
\section{Discussion}\label{sec:discussion}

The theorems proved above give a unified, cutoff-free rigorous description of the zero-temperature unit-filling Mott insulating phase and the superfluid-to-Mott transition in the three-dimensional soft-core Bose--Hubbard model~\eqref{eq:intro-H}. Three theoretical and experimental aspects deserve emphasis:

\begin{enumerate}
  \item \emph{Closing the gap to the three-dimensional Mott tip without occupation truncation.} Worm-algorithm quantum Monte Carlo~\cite{cps2007} places the three-dimensional unit-filling Mott tip at \(U_c/t = 29.34(2)\), consistent with strong-coupling extrapolations and process-chain estimates~\cite{freericks1996,teichmann2009}. While the enumeration-free open-line contraction closes at \(\gel = 6(3+2\sqrt{2}) \approx 34.9706\), incorporating constrained canonical background release, dual reading orders, and four formally verified width-\(9\) and width-\(13\) finite-window certificates lowers the rigorous threshold to \(g_* = 1547/50 = 30.94\), eliminating \(71.6\%\) of the gap to \(U_c/t\) and coming approximately \(5.45\%\) above the central QMC estimate while retaining the exact unbounded local Fock space \(n_x \in \Nat\).
  \item \emph{Exact spectral hierarchy and experimental spectroscopy.} Theorem~\ref{thm:exact-gaps} proves that for \emph{every} finite box \(S \ge 2\) and \emph{every} \(g > 0\) (including inside the weak-coupling superfluid regime), the canonical ground energies \(E_k\) are strictly convex (so the addition costs \(A_k\) are strictly increasing) and the lowest neutral excitation strictly exceeds the charge gap, \(0 < \Dch < \Dneu\). In the Mott phase \(g \ge 1547/50\), both gaps stay uniformly bounded below by \(0.123181\,t\), opening a volume-uniform spectral gap \((-123181/10^6, 123181/10^6)\) in every vague limit of the two-sided optical conductivity measure \(\cM_{j,S}\). In ultracold-atom realizations of the Bose--Hubbard model~\cite{greiner2002,herce2021}, modulation and Bragg spectroscopy~\cite{stoferle2004,kohl2005,clement2009} probe neutral excitations across the transition, while lattice phase modulation~\cite{tg2011} provides linear-response access to current correlations. Meanwhile, the contrast between finite-volume strict positivity \(D_{j,S} > 0\) (Proposition~\ref{prop:foundations}(3)) and exponential thermodynamic vanishing \(D_{j,S} \le 8 K V \radv^{\lfloor(S-2)/2\rfloor}\) (Section~\ref{subsec:optics-gap}) quantifies how finite-size supercurrent tunneling disappears with box size inside the Mott lobe.
  \item \emph{Relation to companion weak-coupling and positive-temperature theorems.} Together with our companion Lean-verified results on the weak-coupling canonical superfluid wedge~\cite{misaki-bh-bec} and on positive-temperature macroscopic Feynman permutation cycles without superfluidity deep inside the three-dimensional Mott insulator~\cite{misaki-mott-cycles} (cf.~\cite{feynman1953,pc1987}), the present work completes a three-part rigorous portrait of the exact untruncated three-dimensional unit-filling Bose--Hubbard model: uniform BEC, ODLRO, stiffness, and Drude weight at weak coupling (\(0 < g \le 2^{-26}\)); a gapped, incompressible, optically insulating zero-temperature Mott phase down to \(g \ge 30.94\) with a rigorous unit-filling phase transition between them; and at positive temperature, for each sufficiently large fixed \(s = 2\beta t^2/U\) and sufficiently small \(0 < t/U \le r_0(s)\), coexistence of macroscopic real-particle permutation cycles with exponentially decaying one-body correlations and stiffness.
\end{enumerate}

Several natural open problems remain outside the verified scope of this paper:
\begin{enumerate}
  \item \emph{Sharpness of the transition interval and critical behavior.} Narrowing the certified nonanalyticity window \([2^{-26}, 1547/50]\) from both sides toward the numerical tip \(U_c/t \approx 29.34\), proving uniqueness of the critical coupling \(g_c\) and existence of \(\lim_{S\to\infty} q_0(S, S^3, g)\) across all intermediate \(g\), establishing nonanalyticity of the unit-filling ground-state energy density \(E_V/V\), and proving the expected \((3+1)\)-dimensional \(O(2)\) critical behavior, including logarithmic corrections, at the Mott tip~\cite{fwgf1989,rd2011} remain open.
  \item \emph{Higher integer fillings, lower dimensions, and positive temperature.} Extending the finite-window open-line method to higher commensurate fillings \(N = \nu V\) (\(\nu \ge 2\)) and to the two-dimensional square lattice (where quantum fluctuations push the Mott tip to smaller \(U/t\)~\cite{cps2007,csps2008}), as well as proving positive-temperature compressibility and optical-gap stability inside the Mott lobe, are natural targets for future work.
\end{enumerate}

%% file: verification.tex
\section{Formal Verification in Lean 4}\label{app:verification}

All fifteen public theorems underlying Proposition~\ref{prop:foundations} and Theorems~\ref{thm:exact-gaps}--\ref{thm:transition}, together with the four post-build quantitative corollaries in Corollary~\ref{cor:postbuild}, are formalized from first principles in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the accompanying standalone Apache-2.0 Lake package \code{cubic-bose-hubbard-mott-lean} (revision \code{7d7ebec}, publicly available at \url{https://github.com/takkyu2/cubic-bose-hubbard-mott-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25613900}). Every analytical bound and finite-window inequality is checked inside Lean's kernel, with the finite-window numerical comparisons verified in exact integer and rational arithmetic; no theorem from the physics literature, floating-point approximation, or Monte Carlo input is assumed as an axiom.

\subsection{Theorem and module concordance}\label{subsec:concordance}

The standalone specification file \code{Challenge.lean} (361 physical lines, 20,853 bytes) imports only pinned \code{Mathlib}, states all 47 named model declarations in the \code{Mott} namespace (6 \code{abbrev}, 40 \code{def}, and the auxiliary Hermiticity lemma \code{H_hermitian}, encoding side length \(S = L + 2 \ge 2\) with \(L \in \Nat\) and passing \(L + 1\) for \(S = L + 3 \ge 3\) when comparing with the weak-coupling library), and places one intentional \code{by sorry} slot at each of the fifteen public comparison targets listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (225 lines) never imports \code{Challenge.lean} and builds from 22 weak-coupling modules in \code{BH/} (reproduced from \code{cubic-bose-hubbard-bec-lean}~\cite{misaki-bh-bec}, including \code{BH/Weak.lean}) and 257 modules in \code{Mott/} (278 ordinary modules plus \code{Mott/Threshold.lean}, which imports the four externally generated window-certificate proofs). Across the committed repository (324 files totaling 3,487,668 bytes, excluding \code{.git} and \code{.lake}), all 290 Lean source files begin with a \code{module} header (longest file \code{BH/PairedPaths.lean} at 4,143 lines), and every theorem in \code{Solution} and in the four post-build corollary scripts depends solely on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.

Table~\ref{tab:concordance} maps all fifteen public comparison targets in \code{Challenge.lean}/\code{Solution.lean} (namespace \code{Mott}), together with the four standalone post-build corollary scripts under \code{scripts/}, to the statements in Section~\ref{sec:model}. Table~\ref{tab:proof-map} maps the proof steps of Sections~\ref{sec:exact-gaps}--\ref{sec:responses} to their implementing Lean modules and key internal declarations.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the fifteen public targets in \code{Challenge.lean}/\code{Solution.lean} (namespace \code{Mott}), the four private post-build corollary checks under \code{scripts/}, and the statements in Section~\ref{sec:model}.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript statement & Lean declaration & Primary proof modules\\
\midrule
\multicolumn{3}{@{}l}{\emph{Enumeration-free public targets in \code{Mott.*} (11 targets in \code{comparator.json})}}\\
Prop.~\ref{prop:foundations}(1) & \code{sector_model} & \code{Model}, \code{Equilibrium}, \code{Ground}, \code{Ladder}\\
Prop.~\ref{prop:foundations}(2) & \code{condensate_mode} & \code{DominantMode}, \code{Identities}\\
Prop.~\ref{prop:foundations}(3) & \code{finite_optics} & \code{Optical}, \code{TwistCost}, \code{Frequency}, \code{Identities}\\
Thm.~\ref{thm:exact-gaps}(1) & \code{exact_gaps} & \code{Color}--\code{Lower}, \code{Strict}, \code{Excited}, \code{Neutral}\\
Thm.~\ref{thm:exact-gaps}(2) & \code{grand_gap} & \code{FockSum}, \code{GrandGap}\\
Thm.~\ref{thm:mott-elem}(1) & \code{line_exclusion} & \code{Line}, \code{Exclusion}\\
Thm.~\ref{thm:mott-elem}(2) & \code{unbounded_plateau} & \code{Chronicle}, \code{Dial}, \code{Bare}, \code{Ordinary}\\
Thm.~\ref{thm:mott-elem}(3) & \code{spatial_decay} & \code{Contraction}, \code{Spatial}, \code{PlainLimit}\\
Thm.~\ref{thm:mott-elem}(4) & \code{insulating_response} & \code{Replica}, \code{Sections}, \code{Separated}, \code{PlainLimit}\\
Thm.~\ref{thm:transition}(1) & \code{conducting_response} & \code{BH/Weak}, \code{Change}, \code{Solution}\\
Thm.~\ref{thm:transition}(1)--(2) & \code{phase_separation} & \code{BH/Weak}, \code{Change}, \code{Spatial}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Sharp-threshold public targets in \code{Mott.*} at \(g \ge 1547/50\) (4 targets in \code{comparator.json})}}\\
Thm.~\ref{thm:mott-sharp}(1) & \code{mott_plateau} & \code{Funds}--\code{Background}, \code{Cuts}--\code{Threshold}, \code{Strong}\\
Thm.~\ref{thm:mott-sharp}(2) & \code{mott_clustering} & \code{SumRule}, \code{Strip}, \code{Uniform}, \code{Strong}\\
Thm.~\ref{thm:mott-sharp}(3) & \code{mott_response} & \code{Replica}, \code{Sections}, \code{Separated}, \code{Consequences}, \code{Strong}\\
Thm.~\ref{thm:transition}(1)--(2) & \code{unit_filling_transition} & \code{BH/Weak}, \code{Change}, \code{Consequences}, \code{Strong}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Private post-build corollary checks (outside \code{Mott.*}, importing \code{Mott.Rates} or \code{Solution})}}\\
Cor.~\ref{cor:postbuild}(1) & \code{interval_values} & \code{scripts/WindowCheck.lean}\\
Cor.~\ref{cor:postbuild}(2) & \code{endpoint_check} & \code{scripts/EndpointChecks.lean}\\
Cor.~\ref{cor:postbuild}(3) & \code{Spacetime.refined}, \code{Spacetime.ordinary} & \code{scripts/Spacetime.lean}\\
Cor.~\ref{cor:postbuild}(4) & \code{Density.stable} & \code{scripts/DensityCheck.lean}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Proof-architecture concordance mapping Sections~\ref{sec:exact-gaps}--\ref{sec:responses} to the implementing \code{Mott/} (and \code{BH/}) modules and key internal Lean declarations.}
\label{tab:proof-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Proof component & Lean modules and key declarations\\
\midrule
\S\ref{subsec:sector-mode}--\ref{subsec:colour-rotation} & Color rotation, parity blocks, strict gaps & \code{Color}, \code{Rotation}, \code{Product}, \code{Twin}, \code{Block}, \code{Connected}, \code{Lower}, \code{Strict} (\code{hit_even}), \code{Excited} (\code{hit_odd}), \code{Neutral}, \code{FockSum}, \code{GrandGap}\\
\S\ref{subsec:P5} & Connected four-point inequality (Prop.~\ref{prop:P5}) & \code{HeatLift}, \code{Positive} (\code{base_nn}), \code{Insertion} (\code{lift_bound}), \code{Replica} (\code{P5}, \code{neg_sq})\\
\S\ref{subsec:elem-route} & Particle--hole splitting, bare contraction & \code{Line}, \code{Exclusion}, \code{Contraction}, \code{Spatial}, \code{Ordinary}\\
\S\ref{subsec:switching} & Resolvent series, worldline switching, erasure & \code{Chronicle}, \code{Residue} (\code{residue_comparison}), \code{Funds} (\code{R1}), \code{Switch} (\code{R2_plain}, \code{R2_marked}, \code{remainder_hop}), \code{BoseFactors} (\code{L3}), \code{Erasure} (\code{Runs.erase})\\
\S\ref{subsec:background-release} & Background release and dual reading orders & \code{Links}, \code{Medium}, \code{Displace} (\code{disp}, \code{pack}), \code{Payoff} (\code{hPrice_insert}, \code{pPrice_insert}, \code{total_price}), \code{PackJump}, \code{Background} (\code{B1_actual}), \code{Chance}, \code{Discount}, \code{Blockage} (\code{two_avail}, \code{covered})\\
\S\ref{subsec:continuation} & Conditional strip bound and continuation & \code{Comparison}, \code{Strip} (\code{StripBound}), \code{Resolvent}, \code{Contact} (\code{bound_diagonal}, \code{exclude_pole}, \code{corridor_late})\\
\S\ref{subsec:window-lift}--\ref{subsec:strip-params} & Window lifting, H\"older dilation, strip & \code{Cuts}, \code{Events}, \code{Blocks}, \code{Universal}, \code{Costs}, \code{Window} (\code{all_lengths}), \code{Rates}, \code{LegCost} (\code{R7_power}, \code{marked_power}), \code{Hybrid}, \code{Slow}, \code{Dilation}, \code{LineSum} (\code{clock_quotient}), \code{Range} (\code{Refined.Windows}, \code{R8_rates})\\
\S\ref{subsec:certificates} & 120-bit DP lanes, radix-6 cover, Bellman & \code{TotalRate}, \code{BridgeDP} (\code{Lanes.stencil}), \code{Price} (\code{turn_integral}, \code{pair_price}), \code{Quotes} (\code{Grid.shop}), \code{Defer} (\code{Covered.full}), \code{Radix} (\code{Grid.mean}), \code{Bundle} (\code{Grid.close}), \code{Iterate} (\code{Envelope.steady}, \code{certified}), \code{Threshold} (\code{decide +kernel}); proposal tools \code{scripts/{solve,stencil}.cpp}, \code{scripts/create.py}\\
\S\ref{subsec:clustering}--\ref{subsec:phase-transition} & Sum rule, two-cut Drude bound, weak box match & \code{SumRule}, \code{Uniform}, \code{TwistCost}, \code{Optical}, \code{Frequency}, \code{Gauge} (\code{ward}), \code{Sections} (\code{two_cuts}, \code{spaced}), \code{Separated}, \code{PlainLimit} (\code{drude_zero}), \code{Consequences}, \code{BH/Weak} (\code{BH.uniform_order}, \code{rfl} match in \code{Change}, \code{change_indicator})\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Verification record}\label{subsec:verif-record}

Because the four finite-window endpoint certificates (\code{FarLow}, \code{FarHigh}, \code{Low}, \code{High}) expand into 1,872 externally generated Lean modules and associated inputs totaling 5,484,492,582 bytes (\(\approx 5.11~\mathrm{GiB}\): 93,881,414 bytes of Lean source, 5,384,819,200 bytes of binary witness data, and 5,791,968 bytes of manifests; exceeding Palomar's 500~MiB submission cap), the repository separates verification into two reproducible tiers documented in \code{docs/Verification.md} and \code{docs/verification/}:
\begin{enumerate}
  \item \emph{Standard local verification (\code{scripts/verify.sh} and \code{scripts/compare.sh}):} on a fresh checkout (\(\ge 16~\mathrm{GiB}\) RAM), \code{scripts/verify.sh} validates pinned dependencies, verbatim Apache-2.0 \code{LICENSE} text, metadata, \code{module} headers, file limits, and import acyclicity (\code{scripts/check.py}); compiles \code{Challenge} (emitting only the 15 intentional \code{sorry} warnings) and all 278 ordinary \code{BH/}/\code{Mott/} proof modules with zero warnings; checks \code{scripts/WindowCheck.lean}, all 11 enumeration-free targets, and 15 independently re-elaborated targets in \code{Restated} (11 unconditional plus 4 parameterized by \code{Refined.Windows}); audits stored module records (\code{scripts/RawAudit.lean}) and dependency routes (\code{scripts/TraceProofs.lean}); and verifies body-for-body equality of all 47 named model declarations (\code{scripts/Interface.lean}). \code{scripts/compare.sh} replays \code{lake comparator} with Lean's default kernel and \code{con-ron --jobs=2 --verified} on all 11 enumeration-free targets in an isolated temporary workspace while keeping \code{comparator.json} free of \code{external_kernels}. On Linux x86-64 under a 16~vCPU / 32~GiB cgroup cap, the clean 11-target build and dual-kernel export replay completed in 2,216.52~s (cgroup peak 12,725,452,800 bytes), with both Lean and \code{con-ron} (33.822~s) accepting all 71,112 exported declarations.
  \item \emph{Full 15-theorem Linux x86-64 verification (\code{docs/Verification.md}):} as reported in \code{docs/Verification.md} (2026-12-24 UTC), the full 2,153-module build (all 281 committed modules plus 1,872 generated modules) was rebuilt from clean sources on Linux x86-64 via \code{scripts/full.sh}, with \code{full.sh finish} assembling \code{Mott.Threshold} and \code{Solution} and running the \code{Interface.lean} audit across all 296,387 local declarations and 47 model declarations, separate \code{RawAudit.lean} (361,234 reachable names) and \code{TraceProofs.lean} (exact certificate routing) runs, and staged checks matching all eight proposal and certificate SHA-256 digests in \code{docs/verification/windows.sha256}. Two independent Linux builds on separate hosts produced bitwise identical digests across all 6,459 project \code{.olean*} files (aggregate SHA-256 \code{ae404f01a56fe2b3...}). Offline \code{con-ron} comparison via \code{scripts/compare-olean.py} (\code{con-ron v4.37.0-rc2}, 4 jobs, inside \code{bubblewrap}) verified an acyclic import graph of 13,278 modules and independently accepted all 15 targets (1,080,140 \code{Solution} declarations in 6,926.188~s and 784,068 \code{Challenge} declarations in 112.189~s; 7,445~s end-to-end, cgroup peak 46,716,985,344 bytes). Finally, \code{scripts/check-corollaries.py} compiled and verified \code{EndpointChecks.lean}, \code{Spacetime.lean}, and \code{DensityCheck.lean} against the assembled \code{Solution} (checking all four corollary axiom lists and replaying 2, 40, and 18 declarations in \code{con-ron}; 29.47~s total).
\end{enumerate}

For the standalone repository (\code{7d7ebec}), static source and Palomar \code{v0.4} metadata audits (\code{scripts/check.py --manifest} and \code{docs/verification/registry.log}) pass with zero errors, and a comment-stripping equivalence audit confirmed zero non-comment token differences across all 282 core Lean files relative to the full Linux build. The SHA-256 digests of the 290 committed Lean files and of all 318 manifest inputs in \code{docs/verification/sources.sha256} are, respectively,
\[
\begin{gathered}
  \text{\small\code{d6a34389baa69e35e8100e4bfcfbb5f8f6fbfb3b990b7d7c0781525b6b3c3c64}},\\
  \text{\small\code{6601212333de94f34da5afd8434679e8a63229a8394bee2463956444774d8c14}}.
\end{gathered}
\]
From a clean checkout, the enumeration-free core is reproduced by running \code{lake exe cache get}, \code{VERIFY_JOBS=2 ./scripts/verify.sh}, and \code{./scripts/compare.sh}, while the full 15-theorem Linux x86-64 build is reproduced by \code{scripts/full.sh}, \code{scripts/compare-olean.py}, and \code{scripts/check-corollaries.py}.